\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}

\usepackage{xcolor,tikz}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The First-Order Logic of IZF},pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\Prf}{\operatorname{Pr}}
\newcommand{\RFN}{\operatorname{RFN}}
\newcommand{\npr}{\operatorname{numPr}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}:~\nolinkurl{#1}}}}
\newcommand{\IZF}{\mathsf{IZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\ts}{\Vdash}
\newcommand{\pow}{\mathcal P}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathbb B}
\newcommand{\bh}{\widehat{\mathbb B}}
\newcommand{\E}{\mathcal E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Pow}{\mathsf P}
\newcommand{\rs}{\Vdash_{\!0}}
\newcommand{\Mdl}{\mathsf M}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\nn}{\neg\neg}
\newcommand{\Th}{\mathsf{S}}
\newcommand{\F}{\mathcal F}
\newcommand{\Up}{\operatorname{Up}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Mx}{\operatorname{Mx}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\Prn}{\operatorname{Prime}}
\newcommand{\Cut}{\operatorname{Cut}}
\newcommand{\Tag}{\operatorname{Tag}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\ar}{\operatorname{ar}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\Dg}{\Delta}
\newcommand{\QL}{\operatorname{QL}}
\newcommand{\IQC}{\mathsf{IQC}}
\newcommand{\CQC}{\mathsf{CQC}}
\newcommand{\vertex}{\operatorname{Vertex}}
\newcommand{\Thm}{\operatorname{Thm}}
\newcommand{\sig}{\operatorname{Sent}^{-}(\Sigma)}

\title{The First-Order Logic of IZF}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Which first-order sentences become theorems of intuitionistic Zermelo--Fraenkel set theory under every substitution of set formulas for their predicate letters? For the equality-free language we identify this logic with the relational fragment of a first-order theory of join-semilattices. Its only axiom scheme forms the join of a singleton subject to a stable condition. Allowing set parameters leaves the logic unchanged. In fact, one computable parameter-free assignment tests all sentences.

The proof constructs a conservative sheaf model whose domain is a quotient of the power object of the natural numbers. We then encode the resulting relation tables in an internal order. A formula detecting when two truth values coincide recovers eventual membership and makes the tables definable without parameters. The characterization gives a semantics on countable Kripke trees and $\Sigma^0_1$-completeness even for one binary predicate. We also determine the strength of the characterization over ZFC. Recovering provability in the auxiliary theory uniformly from either the fixed assignment or the table test on the power set of the natural numbers is equivalent to arithmetic $\Sigma^0_1$-reflection for ZFC. Each equivalence persists with a single binary predicate.
\end{abstract}

\tableofcontents

\section{Introduction}\label{intro}
Let $p$ be a nullary predicate and let $R$ and $S$ be unary predicates. Suppose $R$ and $S$ each have a witness. Can one object witness $R$ when $p$ holds and $S$ when $\neg p$ holds? In symbols, consider
\begin{equation}\label{selection}
 (\exists x\,R(x)\wedge\exists x\,S(x))
    \ \longrightarrow\ \exists z\,\big((p\to R(z))\wedge(\neg p\to S(z))\big)\,.
\end{equation}
Intuitionistic predicate logic does not prove~\eqref{selection}. Yet every substitution of set-theoretic formulas makes it a theorem of intuitionistic Zermelo--Fraenkel set theory~$\IZF$. Given witnesses $a,b$, take
\begin{equation*}
      z=\{u\in a:\nn p\}\cup\{u\in b:\neg p\}\,.
\end{equation*}
Under $p$ the set $z$ equals $a$, and under $\neg p$ it equals $b$. The construction requires no decision of $p$. Its two ingredients are binary union and the restriction of a set by a stable condition.

Friedman and \v S\v cedrov~\cite{FS} proved that full Separation together with a few elementary set axioms takes the first-order logic of a theory strictly beyond intuitionistic predicate logic. Passmann~\cite{CZF} proved that constructive Zermelo--Fraenkel set theory, with restricted Separation, has exactly intuitionistic first-order logic. Iemhoff and Passmann asked for an axiomatization or a concrete class of Kripke models for the logic of $\IZF$~\cite[Question~65]{IP21}. They also asked for the logics of theories satisfying the hypotheses of the Friedman--\v S\v cedrov theorem~\cite[Question~3.4]{IP}. We treat $\IZF$ and the subtheories specified in Corollary~\ref{fragments}.

The example suggests retaining just enough structure to construct $z$ and forgetting membership. The main theorem says that this suffices for every equality-free sentence, with arbitrary alternations of quantifiers.

\subsection{Substitution and the auxiliary theory}
We use $\IZF$ with Extensionality, Empty Set, Pairing, Union, Infinity, Power Set, set induction, full Separation and Collection, in intuitionistic logic with equality. The source language $\Sigma$ has letters $R_{k,i}$ of arity $k$ for all $k,i\in\mathbb N$, including $k=0$. It has no equality, constants or function symbols. We number $R_{k,i}$ by $r=\langle k,i\rangle$, where
\begin{equation*}
       \langle k,i\rangle=(k+i)(k+i+1)/2+i\,.
\end{equation*}
Write $\sig$ for the sentences. Open formulas are treated by universal closure.

Following~\cite[Definitions 2.1--2.6]{IP}, a substitution $\sigma$ assigns to each $k$-ary letter a formula of $\{\in,=\}$ whose free variables are among its $k$ argument places. Arguments may be unused. A nullary letter receives a sentence. Extend $\sigma$ through the connectives and quantifiers, renaming bound variables to avoid capture. We also consider assignments with a finite tuple $\bar z$ of extra set variables, disjoint from the source variables. For any fixed sentence only finitely many letters matter. Define
\begin{align*}
 L=\QL(\IZF)&=\{A\in\sig:\IZF\vdash A^\sigma
                       \text{ for every parameter-free }\sigma\},\\
 L^\#&=\{A\in\sig:\IZF\vdash\forall\bar z\,A^\sigma
                       \text{ for every }\sigma\text{ with parameters }\bar z\}\,.
\end{align*}

\begin{definition}\label{defT}
The theory $\Th$ is formulated in intuitionistic first-order logic with equality. Expand $\Sigma$ by a binary relation $\le$, constants $0,e$ and a binary function $\sqcup$. Require $\le$ to be a partial order with least element $0$, require $\neg(e=0)$, and impose
\begin{equation*}
    x\sqcup y\le z\quad\longleftrightarrow\quad (x\le z\wedge y\le z)\,.
\end{equation*}
For every formula $F$ of the expanded language include the universal closure of
\begin{equation*}\label{scheme}
   \exists y\,\forall z\,\big(y\le z\ \leftrightarrow\ (\nn F\to x\le z)\big)\,.\tag{S}
\end{equation*}
Here $F$ may contain $x$ and other parameters. The variables $y,z$ are distinct and fresh for $x,F$. There are no additional axioms on the predicate letters.
\end{definition}

A formula $s$ is stable in a context if $\nn s\to s$ there. For such $s$ let $x\mid s$ denote the element whose upper bounds $z$ are characterized by $s\to x\le z$. Existence follows from~\eqref{scheme} with $F=s$, and uniqueness follows from antisymmetry. Thus
\begin{equation*}
       s\to (x\mid s)=x,\qquad \neg s\to (x\mid s)=0\,.
\end{equation*}
This is the conditional join of the singleton $\{x\}$. The notation abbreviates a functional relation, expanded before forming any instance of~\eqref{scheme}. The witness in~\eqref{selection} is \mbox{$(a\mid\nn p)\sqcup(b\mid\neg p)$}.

\subsection{The characterization}
There is a second way to test a sentence $A$. For a set $X$, interpret $A$ on $\pow(X)$ by relativizing each individual quantifier to $\pow(X)$ and reading each atom as tuple membership in a table $T_R\subseteq\pow(X)^{\ar(R)}$. Write $H_A[X]$ for the universal closure over these tables, one for each letter occurring in $A$. The zeroth power is a singleton, so a nullary table can represent an arbitrary truth value. We test all bases at once or fix the base $\omega$.
\begin{equation*}
          H_A=\forall X\,H_A[X],\qquad H_A^\omega=H_A[\omega]\,.
\end{equation*}

For either converse below, a given $\IZF$-derivation yields a $\ZFC$ proof that a $\Th$-derivation exists. Passing uniformly from that existence proof to the assertion it proves uses arithmetic $\Sigma^0_1$-reflection for $\ZFC$. This principle states that every arithmetic $\Sigma^0_1$ sentence provable in $\ZFC$ is true.

\begin{theorem}[Characterization]\label{main}
Assume $\ZFC+\RFN_{\Sigma^0_1}(\ZFC)$ in the metatheory. There is a computable parameter-free assignment $\theta$, independent of $A$, such that the following conditions are equivalent for every $A\in\sig$.
\begin{align*}
 A\in\QL(\IZF)\quad&\Longleftrightarrow\quad \Th\vdash A
                   \quad\Longleftrightarrow\quad A\in L^\#\\
                  &\Longleftrightarrow\quad \IZF\vdash H_A
                   \quad\Longleftrightarrow\quad \IZF\vdash H_A^\omega\\
                  &\Longleftrightarrow\quad \IZF\vdash A^\theta\,.
\end{align*}
In particular $L=\Thm(\Th)\cap\sig$ is computably enumerable.
\end{theorem}

The auxiliary symbols may occur throughout a proof in $\Th$. Only its conclusion has to belong to the original language. The assignment in~\eqref{theta} gives a single test even for nullary letters, where there is no argument in which to supply a parameter. The test on $\pow(\omega)$ fails if $\omega$ is replaced by any fixed finite ordinal (Proposition~\ref{finitebase}).

Why should a reflection principle arise in a question about substitution? A sentence can describe the successive configurations of a program without naming any numbers. Its provability in $\Th$ can then record the existence of a finite run. Section~\ref{meta} uses this observation to show that each uniform converse already implies the reflection principle, even with a single binary predicate.

\subsection{Surjections and the proof strategy}\label{easy}
The equality-free hypothesis enters through the following observation.
\begin{lemma}[Pulling back relations]\label{pull}
Let $h:C\twoheadrightarrow D$ be an epimorphism in a topos, with relations on $C$ pulled back along the powers of $h$ from relations on $D$. Each equality-free formula holds at $\bar c$ exactly when it holds at $h\bar c$ in the second structure. The analogous claim holds in set theory for a definable surjection from the class of all sets to a set.
\end{lemma}
\begin{proof}
In the internal language, the atomic assertion is the definition, including for zeroth powers. Equivalences valid for all arguments are preserved by the connectives. For $\exists$ map the witness forward in one direction. In the other use $\forall d\,\exists c\, (hc=d)$ and existential elimination. For $\forall$, substitution of an image suffices in one direction. In the other, take a preimage of an arbitrary argument and use independence of the conclusion from the choice of preimage. Internally all these inferences are intuitionistic. Epimorphisms are stable under base change, so this includes local witnesses. The set-theoretic argument is the same formula induction with the definable graph in place of $h$. Equality in the source would require injectivity at the atomic step.
\end{proof}

If $\Th\vdash A$, interpret its auxiliary symbols on all sets as inclusion, $\varnothing$, $\{\varnothing\}$ and binary union. After any substitution of the primitive predicates, even one with parameters, the witness for~\eqref{scheme} is $y=\{w\in x:\neg\neg F\}$, with $F$ translated. Its required property is exactly the equivalence of $\forall w\in x\,(\neg\neg F\to w\in z)$ and $\neg\neg F\to x\subseteq z$, with $w$ fresh. Thus $\Th\vdash A$ implies $A\in L^\#$. The latter implies $A\in L$ and also $\IZF\vdash H_A$. Indeed, for arbitrary $X$ and tables, take the tables and $X$ as parameters and pull the relations back along the definable surjection $x\mapsto x\cap X$. This map fixes every subset of $X$ and works even when $X=\varnothing$. Instantiating $H_A$ gives $H_A^\omega$. Finally $A\in L$ implies $\IZF\vdash A^\theta$ for every parameter-free assignment $\theta$.

\paragraph{The two converse implications.}
Suppose first that $\IZF\vdash H_A^\omega$. It suffices to find a model $D$ reflecting $\Th$-provability and a surjection onto $D$ from the power object of the natural numbers. We construct them in a sheaf topos in Sections~\ref{completions} and~\ref{epimap}. Pulling relations back along this map turns the arbitrary domain $D$ into the domain of the table test.

Suppose instead that $\IZF\vdash A^\theta$. Now the pulled-back tables have to be recovered by the fixed formulas $\theta_R$. We encode the tables in the order of a diagram in Section~\ref{internal}. A subset of the natural numbers in the diagram may grow along the order. Taking its eventual members gives a second surjection, back to subsets in the base topos. The difficulty is to express eventual membership without naming the order. Sections~\ref{eventual} and~\ref{read} do this by detecting coincidences among truth values and then recovering the points of a cone from its upsets. Section~\ref{finish} interprets these formulas in set theory and proves the theorem.

Sections~\ref{consequences} and~\ref{effective} give the Kripke characterization, the limits of finite tests and the reduction to a single binary predicate. Section~\ref{meta} determines the strength of the uniform proof assertions.

\section{A conservative sheaf model}\label{completions}
We need a model of~$\Th$ that reflects provability and whose elements can be named by subsets of the natural numbers. The first requirement suggests working with definable contexts. The second calls for new subsets, with enough freedom to separate even two names for the same element. We add finite lists of names to the contexts and record what can be learned about them by Boolean coefficients. Only the coefficients are Boolean. The test for an arbitrary formula will still take place in the original Heyting algebra.

\subsection{Definable contexts and stable predicates}
Let $\C$ be the syntactic category of definable contexts of $\Th$. An object $X$ is a formula in a finite context. An arrow $f:Y\to X$ is a graph $G_f\hookrightarrow Y\times X$ with $\Th\vdash\forall y\in Y\,\exists!x\in X\,G_f(y,x)$, modulo provable equivalence on $Y\times X$. Here $x,y$ can be tuples, and sorting is abbreviation by the defining predicates. Composition is existential composition of graphs. Products use concatenated contexts, and equalizers restrict them by equality of the two outputs. These give finite limits. Write $V$ for the one-variable context given by $x=x$, and $\one$ for the empty context with true predicate. Compare the definable classes in~\cite[Remark~8.1]{vdB}. Here we use finite tuples directly, so no coding of tuples in~$\Th$ is required. The category is small in the external metatheory.

Write $H(X)$ for predicates on $X$ modulo provable equivalence, ordered by provable implication in context. This is a Heyting algebra. Its elements will be called old predicates, to distinguish them from elements introduced by completion. Each $f:Y\to X$ has substitution $f^*$ with adjoints $\exists_f\dashv f^*\dashv\forall_f$ on predicates. Quantifying over the fibre of $f$ defines the adjoints. Pullback squares satisfy base change for existential quantification, and
\begin{equation*}
          \exists_f(u\wedge f^*v)=(\exists_f u)\wedge v \,.
\end{equation*}
For example, $\exists_f u$ at $x$ says that there exists $y$ in $Y$ with $G_f(y,x)\wedge u(y)$. In $\forall_f u$ use the universal with $G_f(y,x)\to u(y)$. A fibre in a pullback is given by that same equation after substitution. This proves the base change formula, while moving the fixed conjunct out of the existential gives the second identity. Total functionality implies that substitution preserves implication as well as the finite lattice operations. If $t$ is stable on $Y$, then $\forall_f t=\neg\exists_f\neg t$ in $H(X)$, so it is stable in the whole target context. A predicate $P$ on $X$ also denotes its context inclusion $P\hookrightarrow X$.

Let $\B(X)$ consist of the stable predicates $u=\nn u$ of $H(X)$. It is a Boolean algebra with old finite meets and complements given by negation. Its finite joins are the double negations of the old joins. Write $\bh(X)$ for its complete Boolean algebra completion. Old stable elements are both join-dense and meet-dense there. For instance, take the regular open algebra of the Stone space of $\B(X)$, with old elements the clopens. Density from below follows from the clopen basis, and density from above follows by complement. The trivial algebra is allowed.

\begin{lemma}[Change of context]\label{complete}
On the completions there are functorial maps
\begin{equation*}
 f_!:\bh(Y)\rightleftarrows\bh(X):f^*,
        \qquad f_!\dashv f^*\,,
\end{equation*}
where $f^*$ is a complete Boolean homomorphism. They extend, respectively, $\nn\exists_f$ and substitution on stable predicates. For an old stable $t$ on $Y$ and arbitrary $R\in\bh(X)$,
\begin{equation}\label{forall}
        f^*R\le t\quad\Longleftrightarrow\quad
                          R\le\forall_f t \,.
\end{equation}
Here $\forall_f t$ is old and stable. The extended maps satisfy Frobenius and existential base change. In particular if $W=Y\times_X Z$ with projections $u:W\to Y$, $v:W\to Z$ for $f:Y\to X$, $g:Z\to X$, then
\begin{equation}\label{bc}
 g^* f_! S=v_!u^*S,\qquad
 f_!(S\wedge f^*R)=f_!S\wedge R \,.
\end{equation}
\end{lemma}
\begin{proof}
Substitution preserves Heyting operations. On the old stable algebras it has left adjoint $\nn\exists_f$, and right adjoint $\forall_f$, since a universal of stable predicates is stable. Write $h$ for the old substitution and $\ell$ for its left adjoint. Put
\begin{equation*}
 \widehat h(R)=\bigvee_{a\in\B(X),\ a\le R} h(a),
 \qquad
 \widehat\ell(S)=\bigvee_{b\in\B(Y),\ b\le S}\ell(b)\,.
\end{equation*}
For old $b$ one has $b\le\widehat h(R)$ iff $\ell(b)\le R$. Indeed, the forward direction follows by testing each old upper bound $a$ of $R$, since $\widehat h(R)\le h(a)$, and using meet-density. Conversely $b\le h(\ell b)$ suffices. By join-density this proves the extended adjunction.

The map $\widehat h$ preserves complements. The images of $R$ and $\neg R$ are disjoint by the formula for $\widehat h$. If an old $b$ is disjoint from both, $\ell b$ is disjoint from each old element below either $R$ or $\neg R$ by adjunction and preservation of old complements. Thus $\ell b=0$ and $b=0$. Join-density finishes the complement assertion. As a right adjoint $\widehat h$ preserves all meets, hence also all joins. Functoriality follows from join-density and preservation of joins. Equation~\eqref{forall} follows by testing each old stable element below $R$ with the old right adjoint. On old stable elements~\eqref{bc} follows from the original identities and double negation, which preserves finite meets. Both sides preserve arbitrary joins in each argument separately, so the identities extend by join-density.
\end{proof}

\paragraph{Representing a stable predicate.}
In $\Th$ put $[b]=\neg\neg(e\le b)$ and let $B$ be the context defined by $b=e\mid [b]$, expanded using~\eqref{scheme}. For an old stable $s$ on $X$, let $\langle s\rangle=e\mid s$. Then $[\langle s\rangle]\leftrightarrow s$. Indeed under $s$ the restriction equals $e$, and under $\neg s$ it is zero, so $e\le e\mid s$ is impossible since $e\ne 0$. Stability gives the converse from $\neg\neg(e\le e\mid s)$. Thus $\langle s\rangle:X\to B$ is the unique representative, since $b$ in $B$ is recovered from $[b]$. In particular equality on $B$ is equivalent to $[b]\leftrightarrow[b']$ and is stable. Write $\mathbf f=0$ and $\mathbf t=e$ in this context. No decision of $[b]$ is used.

\subsection{The site of finite lists}\label{site}
A position in a list has a value in~$V$ and a finite set of marks. The marks declare which natural numbers already belong to the subset that will name the value. More marks can be added later. This freedom will separate the codes of distinct positions. A stage $p$ of $\D$ is data
\begin{equation*}
          (X,R,(a_i,M_i)_{i<n}),\qquad
 R\in\bh(X),\quad a_i:X\to V,\quad M_i\subseteq\mathbb N
       \text{ finite}\,.
\end{equation*}
Call $R$ the weight. Two positions remain distinct even if both their arrows and their marks agree. An extension is recorded by an arrow
\begin{equation*}
 h:q=(Y,S,(a'_j,M'_j)_{j<m})\longrightarrow p
\end{equation*}
has an old base map $f:Y\to X$ and an injection $\iota:\{0,\ldots,n-1\}\hookrightarrow\{0,\ldots,m-1\}$ satisfying
\begin{equation*}
 S\le f^*R,\qquad a'_{\iota(i)}=a_i f,\qquad
 M_i\subseteq M'_{\iota(i)} \,.
\end{equation*}
The arrow equalities here are in $\C$, with no relaxation by the weight. Extensions point to the earlier stage. The category is small and has terminal object $(\one,1,())$. For a base change $f:Y\to X$ and $S\le f^*R$ we can always take the unchanged list with values composed with $f$, the original marks and identity index map.

\begin{lemma}[Common extensions]\label{amalgam}
Given arrows into $p$ with bases $f:Y\to X$ and $g:Z\to X$ and source weights $S,T$, they admit a commuting common extension over $W=Y\times_X Z$ with weight $u^*S\wedge v^*T$. Only the indices inherited from $p$ need be identified.
\end{lemma}
\begin{proof}
Take the disjoint union of the lists identifying the two copies of every index of $p$. At an identified position the two pulled back values are equal by commutativity. Use the union of the two mark sets. Enumerate the resulting finite positions once. The two injections give the asserted arrows. This construction works over any commuting pair of base maps with weight below both pullbacks. In particular two copies of one extension may be taken over its own base with both base maps identities, keeping its weight and duplicating all new indices.
\end{proof}

For an old $P\in H(X)$ set
\begin{equation}\label{truth}
 p\rs P\quad\Longleftrightarrow\quad
 \exists s\in\B(X)\ \big(R\le s\text{ in }\bh(X)
                         \ \land\ s\le P\text{ in }H(X)\big)\,.
\end{equation}
For stable $P$ this reduces to $R\le P$ in the completion. For general $P$ the weaker inequality $R\le\nn P$ loses information. At weight one it would accept $Q\vee\neg Q$ for every $Q$. The intermediate bound $s$ in~\eqref{truth} is what lets a Boolean calculation preserve intuitionistic truth.

We also use the tests $\operatorname{mark}(i,k)$ at $p$, true if $R=0$ or $k\in M_i$. Under $h$ these tests pull back to $f^*P$ and $\operatorname{mark}(\iota(i),k)$ respectively. Truth of each test persists. For the old tests substitute the stable witness $s$ along $f$ and use $S\le f^*R$.

Define a sieve $U$ on $p$ to cover when it has the following property. For every arrow $h:q\to p$ and every test at $q$, if the test holds after all arrows in $h^*U$, then it holds at $q$. This is a Grothendieck topology $J$. The maximal sieve works by the identity and stability is built into the definition. For transitivity let $U$ cover $p$ and let $V$ be a sieve whose pullback along each member of $U$ covers. If a test at $q$ holds along $h^*V$ for $h:q\to p$, restrict it along each $k\in h^*U$. It holds along $(hk)^*V$, a cover, and hence after $k$. Descent along $h^*U$ yields the test at $q$. The empty sieve covers exactly at weight zero, by the old bottom test. At weight one~\eqref{truth} simply means $P=1$ in $H(X)$.

\begin{lemma}[Three covering families]\label{covers}
At $p=(X,R,(a_i,M_i)_{i<n})$ the following are covers.
\begin{enumerate}
\item Take finitely many old $f_j:X_j\to X$ whose images jointly contain an old stable $s\ge R$. Use unchanged lists and weights $f_j^*R$.
\item Append a label with any old value $a:X\to V$ and no marks, keeping the base, weight and old positions unchanged.
\item Given $b\in\bh(X)$ with $b\le R$, take the projection $\pi:X\times B\to X$ with unchanged list. With $t=[z]$ for the variable $z$ in $B$, give the source weight
\begin{equation}\label{graph}
    S_b=(\pi^*b\wedge t)\vee
         \big(\pi^*(R\wedge\neg b)\wedge\neg t\big)
                       \quad\text{in }\bh(X\times B)\,.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
In (1) the inequality about images means $s\le\bigvee_j\im f_j$ in the original Heyting algebra. After base change, the sieve contains a family of the same kind, by pulling back the old maps and keeping the list of the new base stage. It suffices to check descent for such a family. If $P$ holds after each map, take stable $t_j$ witnessing $f_j^*R\le t_j\le f_j^*P$ in the sense of~\eqref{truth}. Then
\begin{equation*}
                        s\wedge\bigwedge_j\forall_{f_j}t_j
\end{equation*}
is old stable, dominates $R$ by~\eqref{forall}, and implies $P$ by the image condition. Marks descend since for $R\ne 0$ at least one $f_j^*R$ is nonzero. Otherwise the same calculation applied to bottom would give $R=0$.

In (2) any extension of $p$ can append a fresh copy of the transported label, with no change to its base, weight or existing marks. This is an arrow in the pulled-back sieve and reflects all tests at that stage.

For (3), after a base change with base map $f:Y\to X$ and weight $T$, use the same construction with $b'=T\wedge f^*b$. The resulting arrow factors into the required sieve since its source weight is below $(f\times\id_B)^*S_b$. Indeed $T\wedge\neg(T\wedge f^*b)=T\wedge f^*(\neg b)$ in the completion, and $T\le f^*R$. Thus we need only check descent for~\eqref{graph}. If $\pi^*P$ holds there, choose an old stable $d(x,z)$ with $S_b\le d$ and $d\le\pi^*P$. Write $d_0=d(x,\mathbf f)$ and $d_1=d(x,\mathbf t)$. Pullback along the two constant sections, using the complete Boolean homomorphisms of Lemma~\ref{complete}, gives
\begin{equation*}
 b\le d_1,\qquad R\wedge\neg b\le d_0,\qquad
                   R\le r=\nn(d_0\vee d_1)\,.
\end{equation*}
In the definition of $r$ the inner disjunction is old. We claim in the original Heyting order that
\begin{equation}\label{arms}
           r\ \le\ d(x,\langle d_1\rangle)\ \le\ P \,.
\end{equation}
Write $D_*=d(x,\langle d_1\rangle)$. Under $d_1$ the argument is $\mathbf t$, so $D_*$ holds. Under $d_0\wedge\neg d_1$ it is $\mathbf f$, so again $D_*$ holds. Consequently $\neg D_*$ implies first $\neg d_1$ and then $\neg d_0$, contradicting $r$. Since $D_*$ is stable by substitution, this gives $r\le D_*$. The second inequality follows from $d\le\pi^*P$. Thus a single old stable bound implies $P$ itself. The same two constant sections show that $S_b=0$ implies $R=0$, so marks descend.
\end{proof}

\subsection{The forcing lemma}\label{truthsec}
Put $\E=\operatorname{Sh}(\D,J)$ and write $\Mdl$ for the following functor from $\C$ to $\E$. For each old context $Z$ take the presheaf
\begin{equation*}
                  p\longmapsto \Hom_{\C}(X,Z)
\end{equation*}
at a stage with base $X$, with restriction by precomposition on the base. Write $\Mdl Z$ for its associated sheaf and $D=\Mdl V$. The presheaf construction preserves finite limits, and so does associated sheaf. In particular old subobjects give subobjects after applying $\Mdl$. Interpret all relation symbols of $\Th$ by this construction from the old subobjects, and functions by their old maps. Equality in $D$ is its diagonal.

We write $p\ts F$ for ordinary sheaf forcing at the stage, equivalently the generalized context given by the sheafified representable of $p$. Every section of $\Mdl Z$ is locally represented by an old arrow into $Z$. Two such presentations that agree in the associated sheaf agree literally in the presheaf on a covering sieve. These are the local surjectivity and local equality properties of associated sheaf, also immediate from its construction by matching families. We use the ordinary Kripke--Joyal clauses for this site~\cite[Chapters III and VI]{MM}. Subcanonicity is unnecessary. Sheafified representables generate $\E$, and a map from one such generator to another is locally induced by arrows of the site, by the same local presentation property. Thus testing implication and universal quantification on site arrows suffices, with locally presented arguments for quantifiers.

\begin{lemma}[Forcing at a weighted context]\label{truthlemma}
For any first-order formula $F$ in the old language and any tuple of old arrows $\bar c:X\to V$, at each stage $p$ over $X$,
\begin{equation*}
             p\ts F^D(\bar c)
             \quad\Longleftrightarrow\quad
             p\rs F(\bar c)\,.
\end{equation*}
The same statement holds for definable context sorts, maps and predicates interpreted by $\Mdl$.
\end{lemma}
\begin{proof}
For an old subobject $P$ evaluated at a named tuple, membership after sheafification means local factorization through the subobject, with equality of the named arrows locally literal after refinement. This implies the right side by descent. Conversely if an old stable $s\ge R$ implies that membership, the restriction to $s$ is a cover by Lemma~\ref{covers}(1). There the tuple factors literally, proving the atomic case. This includes equality. Bottom corresponds to weight zero. Conjunction uses intersection of stable bounds.

For disjunction, a cover on which the respective disjuncts hold implies the old disjunction by induction and descent. If an old stable $s\ge R$ implies the disjunction, the old subcontexts of $s$ on which the individual disjuncts hold cover by Lemma~\ref{covers}(1). For an existential the same argument uses the context of a witnessing variable and the matrix over $s$. The image of its projection contains $s$. Conversely refine local witnesses to old arrows, apply induction to the matrix and descend the old existential.

For implication let the two old predicates on $X$ be $P,Q$. An old stable bound implying $P\to Q$ pulls back to any extension. Intersecting it with a stable bound witnessing $P$ yields one witnessing $Q$. Conversely, given the sheaf implication, take the extension along $i:P\hookrightarrow X$ with weight $i^*R$ and unchanged list. There the antecedent holds. By induction some old stable $t$ satisfies $i^*R\le t$ and $t\le i^*Q$. Then $\forall_i t$ is old stable, dominates $R$ by~\eqref{forall} and satisfies $\forall_i t\le\forall_i i^*Q=(P\to Q)$ in $H(X)$.

For a universal the forward direction from the old test to forcing uses substitution at any extension, locally representing any given argument by an old arrow. In the other direction use the extension along $\pi:X\times Z\to X$ with weight $\pi^*R$, where $Z$ is the quantified sort. Apply the universal to the generic second coordinate. For the resulting stable bound $t$ on the product, $\forall_\pi t$ is an old stable bound on $X$ by~\eqref{forall}, and gives the required old universal.
\end{proof}

\begin{corollary}[Conservativity]\label{conservative}
For any sentence $F$ of the expanded language,
\begin{equation*}
                     \E\models F^D\quad\Longleftrightarrow\quad
                     \Th\vdash F \,.
\end{equation*}
\end{corollary}
\begin{proof}
Evaluate Lemma~\ref{truthlemma} at the terminal stage of weight one. Its representable is terminal. At weight one the only stable upper bound is one itself.
\end{proof}

\section{A quotient of the power object}\label{epimap}
We construct an epimorphism from $\Pow_\E(N)$ onto the domain $D$ of the conservative model. Appending a position to a list will give each element of $D$ a code locally. The difficulty is to define a value for \emph{every} subset of $N$ in a way that commutes with restriction. At each position we collect the weights of all extensions where the subset agrees with the code at that position. The construction works because a subset already present cannot acquire a nonzero coefficient at a newly added position.

\subsection{Realizing coefficients locally}\label{coef}
At a stage $p$ over $X$ of weight $R$, a coefficient is an element $b\le R$ of $\bh(X)$. For an arrow $h:q\to p$ over $f:Y\to X$ with source weight $S$ its restriction is $S\wedge f^*b$.

\begin{lemma}[Local representation]\label{lift}
Each coefficient $b$ determines a section $\lambda_p(b)$ of $\Mdl B$ at $p$, naturally under restriction. The coefficients $0,R$ give respectively the constant sections $\mathbf f,\mathbf t$.
\end{lemma}
\begin{proof}
A presentation of $b$ along $h:q\to p$ is an old arrow $z:Y\to B$ such that
\begin{equation}\label{pres}
                   S\wedge[z]=S\wedge f^*b \,.
\end{equation}
Such presentations exist on a cover. Use Lemma~\ref{covers}(3) with $z$ the generic second coordinate, since $S_b\wedge t=S_b\wedge\pi^*b$. Presentations pull back. Two presentations $z,z'$ over the same arrow yield equal sheaf sections. Indeed~\eqref{pres} says that $S$ is below the Boolean equivalence of $[z]$ and $[z']$. For stable predicates this is the old stable predicate $z=z'$. The implication between stable predicates is stable and is their Boolean implication in the regular algebra. Thus~\eqref{truth} and Lemma~\ref{truthlemma} give equality.

All presenting arrows form a covering sieve and their indicated sections are a matching family by this uniqueness. Glue it. A restriction of the result agrees locally with the presentations of the restricted coefficient and therefore agrees everywhere. The final assertion follows by presenting the two constants on the identity arrow.
\end{proof}

The map that will use these sections is the definable arrow
\begin{equation*}
  \mu:V\times B\longrightarrow V,\qquad \mu(x,z)=x\mid[z]\,.
\end{equation*}
Its image $\Mdl\mu:D\times\Mdl B\to D$ satisfies $\Mdl\mu(x,\mathbf f)=0$ and $\Mdl\mu(x,\mathbf t)=x$. The binary join in $D$ is associative, commutative and idempotent, with neutral element $0$. All these equations hold already in $\C$.

\subsection{Codes and their coefficients}
Let $N=\coprod_{k\in\mathbb N}\one$ in $\E$, the actual natural numbers object of this Grothendieck topos. Write $\Pow(N)$ for its power object. For each position $i$ of $p$ define a section $m_p(i)$ of $\Pow(N)$ over $p$ as follows. At an extension $h:q\to p$ with index map $\iota$, numeral $k$ belongs to this subset precisely when $\operatorname{mark}(\iota(i),k)$ holds at $q$. This is persistent and local by construction of $J$. More explicitly, for each $k$ this predicate defines a $J$-closed sieve on $p$ by the descent test for marks. Such sieves are exactly subobjects of the sheafified representable of $p$. Products distribute over coproducts, so these subobjects specify the desired subobject of the product with $N$. Thus
\begin{equation*}
                       m_p(i)|_h=m_q(\iota(i))\,.
\end{equation*}
At nonzero weight different positions have different codes. Choose a natural number absent from the two finite sets of marks. An extension of the same weight can mark just the first position with that number. The two membership tests then differ. This argument distinguishes positions even when their old values agree. The second mark fails the test at that extension. Its negation need not be forced. The distinction survives each nonzero-weight extension, because the two positions stay distinct and carry only finite marks.

Let $C$ be an arbitrary section of $\Pow(N)$ over $p$, and let $U_i(C)$ consist of all arrows $h:q\to p$ on which $C|_h=m_q(\iota(i))$. This is a sieve, with equality of sections in the sheaf. Define
\begin{equation}\label{coefs}
  b_i^p(C)=\bigvee_{h:q\to p\ \mathrm{in}\ U_i(C)} f_! S_q
                   \quad\text{in }\bh(X)\,,
\end{equation}
where $f$ is the base of $h$ and $S_q$ the weight of $q$. Each summand is below $R$ by adjunction. The join is small because the site is small.

This join records the possible agreements after extension. It need not be represented by a formula on $X$. Lemma~\ref{lift} turns it into an argument of $\Mdl\mu$.

\begin{lemma}[Transport and fresh positions]\label{transport}
For an arrow $h:q\to p$ over $g:Z\to X$ with weight $T$ at $q$ and index map $\iota$,
\begin{align}
 b_{\iota(i)}^q(C|_h)&=T\wedge g^*b_i^p(C),\label{old}\\
 b_j^q(C|_h)&=0\qquad(j\notin\im\iota).\label{fresh}
\end{align}
At a stage of weight $R$ the coefficients of $m_p(i)$ are $R$ at $i$ and zero at every other position.
\end{lemma}
\begin{proof}
For the upper bound in~\eqref{old}, any contributing arrow into $q$ over $v$ with weight $L$ has $v_!L\le T$. Its composite contributes $(gv)_!L$ to $b_i^p(C)$. By adjunction $v_!L\le g^*b_i^p(C)$.

For the lower bound take a contributing arrow into $p$ over $f:Y\to X$ with weight $S$. Form the common extension in Lemma~\ref{amalgam}. Only the base square must be a pullback. The square of lists need only commute. Writing $u,v$ for the projections of $Y\times_X Z$, the arrow to $q$ contributes
\begin{equation*}
 v_!(u^*S\wedge v^*T)=T\wedge g^* f_!S
\end{equation*}
by~\eqref{bc}. The code equality at that extension follows from commutativity on the shared positions. Taking the join gives the lower bound since $g^*$ preserves arbitrary joins.

For~\eqref{fresh}, suppose $k:r\to q$ contributes for such a $j$. Form two copies of $r$ over $p$ via $hk$, on the very same base as $r$, using both identity base maps and retaining the weight of $r$. Identify only the positions from $p$. The two copies of the image of $j$ are distinct. The composites to $p$ agree, so the two codes must both equal the restriction of $C$ there. This is impossible at nonzero weight. Thus every contributing source has weight zero. This argument uses the freedom to repeat values at distinct positions.

Finally for $C=m_p(i)$ the identity contributes $R$. At any other position every contributing arrow has weight zero by the injectivity of the index maps and distinguishability of the codes.
\end{proof}

\subsection{From codes to a quotient}
\begin{theorem}\label{epi}
There is an epimorphism $\Pow(N)\twoheadrightarrow D$ in $\E$.
\end{theorem}
\begin{proof}
At stage $p$ with $n$ positions use the finite expression
\begin{equation}\label{rdef}
 r_p(C)=\bigsqcup_{i<n}\Mdl\mu\big(a_i,\lambda_p(b_i^p(C))\big)
       \quad\text{in }D(p)\,.
\end{equation}
Here $a_i$ also denotes its image in the associated sheaf. We iterate the binary join, taking $0$ for the empty list. Thus the only inputs to the restriction operation are genuine sections. By~\eqref{old} and Lemma~\ref{lift}, old terms restrict to the corresponding new terms. By~\eqref{fresh} all additional terms are zero. Commutativity and associativity show naturality, so these maps of sections define a morphism of sheaves. By the last assertion of Lemma~\ref{transport}, $r_p(m_p(i))=a_i$. This evaluation of~\eqref{rdef} uses only the two equations for restriction by $\mathbf t$ and $\mathbf f$, and imposes no requirement that the coefficients for arbitrary $C$ form a partition.

Now each section of $D$ is locally represented by an old arrow $a:X\to V$. Use Lemma~\ref{covers}(2) to append one position with value $a$. Its code gives a preimage on that cover. Thus $r$ is locally onto, as claimed.
\end{proof}

At the terminal stage the list is empty, so every global subset maps to zero. A local preimage of $e$ appears on the cover that appends a position with value $e$. This explains why local surjectivity is the relevant property.

\section{Encoding tables in an internal order}\label{internal}
The epimorphism of Theorem~\ref{epi} puts all relations on a familiar domain, but the relations themselves are still parameters. To remove them we change the ambient topos. In an internal poset $K$ we repeat an interval with a vertex for every row of every table. The number of leaves above each tag records a symbol or an entry. The language in which we must recover the rows has no symbol for $K$. Its point of access to the order will be the object of truth values of the diagram topos.

Throughout Sections~\ref{internal}--\ref{read}, let $\E$ be any Grothendieck topos with a generating family such that each member $U$ satisfies
\begin{equation}\label{size}
                   |\Sub_{\E}(U)|\le\beth_2 \,.
\end{equation}
Here $\beth_0=\aleph_0$ and $\beth_{i+1}=2^{\beth_i}$ externally. The topos constructed above meets this hypothesis. The syntax is countable, each Boolean completion has cardinal at most $2^{\aleph_0}$ by join-density, and the lists are finite. Thus $\D$ has at most $\beth_1$ arrows. Subobjects of each sheafified representable are closed sieves and there are at most $\beth_2$ such sieves. We shall apply~\eqref{size} only after passing to a jointly epimorphic family of maps from these generators.

Write $N$ for the natural numbers in $\E$, and $Y=\Pow_{\E}(N)$. Choose any family of subobjects
\begin{equation*}
              T_R\hookrightarrow Y^{\ar(R)},\qquad R\in\Sigma \,.
\end{equation*}
Only a finite selection is needed at a time, and the remaining relations can be taken empty. A nullary table is a subobject of $\one$. The index $r$ of a symbol $R$ is fixed independently of the tables.

\subsection{Generalized stages and their cones}\label{diagrams}
Let $K$ be an internal poset of $\E$, and $\F$ its category of internal covariant diagrams. Such a diagram is an object over $K$ with maps $X_t\to X_s$ for $s\ge t$, internal to $\E$, satisfying identity and composition. Write $x|_s$ for transport, and $\Dg$ for the functor taking a constant diagram with identity transports.

Formulas must be evaluated over arbitrary base contexts, since global points need not detect equality of subobjects. For a generalized stage $t:U\to K$ define the diagram
\begin{equation*}
             B_t(s)=\{u\in U:t(u)\le s\}\ \hookrightarrow U
\end{equation*}
with transitions given by inclusions. There is a natural bijection
\begin{equation}\label{cone}
 \Hom_\F(B_t,X)\ \cong\ \Hom_{\E/K}((U,t),X)\,.
\end{equation}
Evaluate at $(u,t(u))$ in one direction, and transport the given argument to all $s\ge t(u)$ in the other. Even when $t$ factors through a global point of $K$, the cone $B_t$ retains the context $U$.

\begin{lemma}[Evaluation of diagrams]\label{diagsem}
The category $\F$ is a Grothendieck topos. Write $[\![G]\!]_t$ for the subobject of $U$ on which a formula $G$ with generalized arguments at $t$ holds. In the following display we also use $t\ts G$ for the corresponding predicate in $\E$. The operations $\bot,\top,\wedge,\vee,\exists$ are computed at the current stage in the base. Implication and the universal quantifier are given in the internal language of the base by
\begin{equation*}
\begin{aligned}
 t\ts C\to D
   &\quad\Longleftrightarrow\quad
   \forall s\ge t\,\big((s\ts C|_s)\to(s\ts D|_s)\big),\\
 t\ts\forall x:X\,G
   &\quad\Longleftrightarrow\quad
   \forall s\ge t\,\forall x\in X_s\, (s\ts G|_s(x))\,.
\end{aligned}
\end{equation*}
Here restriction transports all parameters. All assertions commute with base change $U'\to U$.
\end{lemma}
\begin{proof}
Write $\E=\operatorname{Sh}(\mathcal A,J_0)$ for a small site. Use the small category with objects $(V,s)$, for $V\in\mathcal A$ and $s\in K(V)$, and arrows $(V',s')\to(V,s)$ over $h:V'\to V$ with $h^*s\le s'$. Generate the topology by base covering families at the restricted stage $h^*s$. After a further arrow their pullbacks contain base covers at the new stage, by persistence of the inequality. Every arrow factors as a vertical change of stage over the source followed by a horizontal restriction. Consequently agreement on all horizontal refinements of a base cover gives compatibility on its generated sieve, by further vertical restriction. A diagram gives a sheaf by taking fibres. Conversely for a sheaf $H$ the assignment $V\mapsto\coprod_{s\in K(V)} H(V,s)$ is a sheaf over $K$, by horizontal gluing first of stages and then of sections. Restriction along vertical arrows supplies its action. These constructions are inverse up to natural isomorphism.

Subobjects of a diagram are subfamilies closed under transitions. Intersections, unions and images of such families are computed in $\E/K$, since the resulting subfamilies are still closed under transitions. For an image this follows by locally taking a preimage and transporting it. Thus an existential at $t$ allows a cover in the base, with no increase of $t$ required. For implication the displayed condition is persistent and is the largest subfamily whose intersection with the antecedent lies in the consequent. For the universal it is the largest subfamily whose pullback to the extended context lies in the matrix. This proves the clauses as equalities of subobjects, hence for all generalized arguments. Equivalently they follow by testing on the cones~\eqref{cone}.
\end{proof}

Consequently every first-order formula on constant diagrams with constant relations is computed as in $\E$. Induct on formulas, using $s=t$ for the reverse conditions at implication and universal quantification. If $K$ has a global stage, $\Dg$ therefore reflects validity of these first-order assertions. In addition $\Dg N=\coprod_{n\in\mathbb N}\one_\F$ is the natural numbers object of $\F$ because coproducts of diagrams are pointwise.

For later use, the power object adjunction gives
\begin{equation}\label{powercone}
 \Hom_\F(B_t,\Pow_\F X)=\Sub_\F(B_t\times X)\,.
\end{equation}
In other words an element of $\Pow_\F X$ at $t$ is a family of subobjects of $X_s$ over all $(u,s)$ with $s\ge t(u)$, closed under transport. Equality of such elements means equality on the
\emph{whole} cone. When $X=\one$, the resulting fibre of $\Omega_\F$ is the base object of internal upsets of the cone, with restriction to smaller cones for transition. When $X=\Dg N$ one gets increasing families of subsets of $N$. These descriptions are valid in the slice over any $U$, including when the transitions are not injective. They do not identify the two power objects $\Pow_\F(\Dg N)$ and $\Dg\Pow_\E(N)$.

\subsection{A type with many distinct sections}
In a topos with natural numbers object define
\begin{equation*}
 I_0=N,\qquad I_{a+1}=\{S\in\Pow(I_a):
      \forall i\in I_a\,(\neg\neg(i\in S)\to i\in S)\},\qquad I=I_3\,.
\end{equation*}
The expression will be used both in $\E$ and in $\F$. In $\E$, $I$ has a family indexed externally by a set of size $\beth_3$ whose global sections are pairwise apart, in the sense that for two different indices their equalizer is zero. Start with the numerals. Given such a family $(x_b)_{b\in B}$ in $I_a$, for each external subset $S$ of $B$ form the union of the singleton subobjects of $x_b$ for $b\in S$, then take its double-negation closure. At a test section $x_c$, the membership truth value before closure is top or bottom according to $c\in S$, by disjointness and pullback stability of unions. These two values are unchanged by double negation. Testing at a differing index proves apartness for different subsets. For example, if two of the new sections agree on a context, the two different membership values agree there, and that context is initial. This proves exactly the zero-equalizer assertion, also in the vacuous case of a degenerate topos. We never require a listing of all sections of $I$, or decidable equality on $I$.

\subsection{The coding intervals}\label{blocks}
The type $I$ will serve a different purpose from the tables. Its vertices allow a family of truth values to remain distinct up to a prescribed stage. The length of the order will force some two of them to agree eventually. Fix externally $\kappa=(\beth_3)^+$, a regular cardinal in the metatheory. Use a delimiter $d_\alpha$ for each $\alpha<\kappa$, linearly ordered by their indices. The index object is the coproduct of copies of $\one$, so a generalized index is locally an ordinary ordinal below $\kappa$. Each successive interval between $d_\alpha$ and $d_{\alpha+1}$ has the same construction. We describe its cover edges, directed upward.
\begin{enumerate}
\item One short arm has a single point between the delimiters.
\item The long arms have three interior levels, called vertices, tags and leaves. Each vertex covers the lower delimiter. A tag covers just its own vertex. A leaf covers just its own tag. The upper delimiter covers every leaf and the short-arm point.
\item There is one vertex for each $i\in I_{\E}$, having one tag with one leaf. There is also a vertex for each $(R,\bar Y)$ with $\bar Y\in T_R$. Its tags and their numbers of private leaves are as follows, using the index $r$ of $R$ and the primitive recursive Cantor pairing $\langle l,n\rangle$ on natural numbers.
\end{enumerate}
\begin{equation*}
\begin{array}{ll}
 \text{one mandatory tag} & 2r+2,\\
 \text{one tag per }(l,n)\text{ with }l<\ar(R),\ n\in Y_l\qquad
                          & 2\langle l,n\rangle+3 .
\end{array}
\end{equation*}
Figure~\ref{fig:block} shows how the lengths of paths identify an interval and how the numbers of leaves identify a row within it.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1.02cm,font=\small,
    pt/.style={circle,fill=black,inner sep=1.65pt},
    endpoint/.style={circle,draw,fill=white,inner sep=2pt},
    edge/.style={line width=.55pt}]
  \coordinate (lo) at (0,0);
  \coordinate (hi) at (0,4.6);
  \coordinate (short) at (-5.2,1.05);
  \coordinate (i) at (-1.28,1.05);
  \coordinate (it) at (-1.28,2.15);
  \coordinate (il) at (-1.28,3.35);
  \coordinate (row) at (2.6,1.05);
  \coordinate (even) at (1.1,2.15);
  \coordinate (odd) at (4.1,2.15);
  \draw[edge] (lo)--(short)--(hi) (lo)--(i)--(it)--(il)--(hi)
    (lo)--(row) (even)--(row)--(odd);
  \foreach \x in {0.05,0.75,1.45,2.15}{
    \draw[edge] (even)--(\x,3.35) node[pt]{}--(hi);}
  \foreach \x in {3.4,4.1,4.8}{
    \draw[edge] (odd)--(\x,3.35) node[pt]{}--(hi);}
  \node[endpoint,label=below:{$d_\alpha$}] at (lo) {};
  \node[endpoint,label=above:{$d_{\alpha+1}$}] at (hi) {};
  \node[pt,label=left:{short arm}] at (short) {};
  \node[pt,label=right:{$i$}] at (i) {};
  \node[pt] at (it) {};
  \node[pt] at (il) {};
  \node[pt,label=right:{$(R_{1,0},\{0\})$}] at (row) {};
  \node[pt,label=left:{symbol}] at (even) {};
  \node[pt,label=right:{entry}] at (odd) {};
\end{tikzpicture}
\caption{Selected arms of one interval, ordered upwards. The middle vertex $i\in I_\E$ has one leaf above its tag. For a table containing $\{0\}$, the unary row on the right has four leaves above the symbol tag since $r=1$, and three above its only entry tag since $\langle 0,0\rangle=0$. Both long arms have length four.}\label{fig:block}
\end{figure}
A conditional tag is indexed by actual membership, with no decision of that membership required. All long arms have full paths of length four from delimiter to delimiter. In particular the $I_{\E}$ vertices guarantee such a path even if all the tables are empty. The object of vertices in each copy is $I_\E+\coprod_{R\in\Sigma}T_R$. For a row $\bar Y$ the tag fibre is $\one+\sum_{l<\ar(R)}\{n\in N:n\in Y_l\}$. Over a tag of count $m$, the leaf fibre is $\{j\in N:j<m\}$. The parent maps are the projections of these dependent sums. The identity of the tag stays part of each leaf.

Take the reflexive and transitive closure of the edges within each interval. Every interior point of one interval is below every interior point of a later one. At a limit index the delimiter is above all earlier intervals. This defines an internal poset by the specified layers and incidences, including between intervals at transfinite distance. It has a least element $d_0$, and any two points have a common later delimiter. If $s\ge t$, then either $s=t$ or $s$ is at a strictly later rank, where rank records the ordinal block and the level within it. Give the short-arm point the rank of the vertices. The two alternatives are disjoint and decidable for comparable pairs since comparable points of the same rank coincide. This does not decide equality of arbitrary vertices. Write $s>t$ for the second alternative. In particular there is no appeal to an internal well-ordering of a power object or to the internal regularity of the ordinal index.

\section{Defining eventual truth by a collision}\label{eventual}
A truth value $q$ at $t$ in $\F$ is an upset as above. Define in the base
\begin{equation*}
                    \ev_t(q)=(\exists s\ge t)\,q(s)\,.
\end{equation*}
Directedness and persistence imply $\ev_s(q|_s)=\ev_t(q)$ for $s\ge t$. Indeed a witness and $s$ have a common later point. This gives a morphism $\Omega_\F\to\Dg\Omega_\E$. The constant upset with value $\ev_t(q)$ is the least constant upset containing $q$. Our task is to define its membership by a formula without the poset.

There are two reasons to use a large family of truth values. Given a witness for $q$, we can distinguish the members of the family by their behaviour at vertices beyond that witness. Conversely, along a sufficiently long chain of delimiters the values of each member stabilize. There are then too few possible values to distinguish the whole family. To express both facts by one formula, we first need to know that the indexing type has not changed.

\begin{lemma}[Stable powers]\label{stabletype}
The type $I$ calculated in $\F$ is canonically $\Dg I_\E$.
\end{lemma}
\begin{proof}
At any $s\ge t$, the value of $\neg q$ is $\neg\ev_s(q|_s)$ in the base, by the forcing clause for implication. It is constant along the cone. Applying this twice gives the constant value $\neg\neg\ev_t(q)$ for $\neg\neg q$. In particular if $q$ is stable on this cone, then $q(s)=\neg\neg\ev_t(q)$ at every $s\ge t$, by applying the stability implication there and using the reverse implication valid for any proposition. A stable subobject of a constant diagram over a cone therefore has constant membership in each argument and those membership values are stable in the base. Conversely any such subobject in the base gives one over the cone. The correspondence commutes with restriction, and induction starting with $\Dg N$ gives the stated isomorphism.
\end{proof}

For $u:\Omega$, write $[u]$ for the proposition classified by $u$, equivalently $u=\top$ (in set notation $0\in u$ for $u\subseteq\{0\}$). This notation from now on is independent of the auxiliary sort $B$. In particular $t\ts [u]$ has value $u(t)$, since persistence carries $u(t)$ to every successor. Equality of two truth values, however, compares their whole cones. We use this dependence on later stages in the following formulas of $\F$.
\begin{equation}\label{collision}
\begin{split}
 \Col(f)&=\exists i,j\in I\,\big(\neg(i=j)\wedge f(i)=f(j)\big),\\
 J(q)&=\exists f\in\Omega^I\ \big(\Col(f)\to [q]\big)\,.
\end{split}
\end{equation}
In particular, the implication is within the scope of the existential.

\begin{lemma}[Collision test]\label{coll}
For every $t$ and every $q$ at $t$,
\begin{equation*}
                       (t\Vdash J(q))=\ev_t(q)
\end{equation*}
as truth values in the base, in all generalized contexts.
\end{lemma}
\begin{proof}
Fix $t:U\to K$ and let $q$ be a persistent subobject of $B_t$. We prove both inclusions in $\Sub_\E(U)$, so that the conclusion will also apply with arbitrary further parameters.

\smallskip\noindent\emph{From an eventual witness to a function.}
Restrict to the subobject $\ev_t(q)$ and cover it by contexts on which a witness $s\ge t$ with $q(s)$ is given. Next split the ordinal index of $s$ by the coproduct presentation of the levels. We may now fix an external $\alpha$ whose delimiter $d_\alpha$ is strictly later than $s$. In this context define a predicate on $B_t\times\Dg I_\E$. At a point $w\ge t$ and an argument $i$ its value is
\begin{equation*}
  \begin{cases}
  \bot,&w\le d_\alpha,\\
  i=i',& w\text{ is the }I_\E\text{ vertex }i'\text{ in interval }\alpha,\\
  \bot,&w\text{ is a row vertex or the short point in that interval},\\
  \top,&w\text{ is a tag or leaf there, or }w\ge d_{\alpha+1}.
  \end{cases}
\end{equation*}
These cases are disjoint by the coproducts of node types. The second line uses equality as a predicate and does not decide it. The predicate is persistent, since a strict successor of a vertex is in the last line. By classification and transposition, using Lemma~\ref{stabletype}, this is a section $f$ of $\Omega^I$ over $B_t$.

For $t\le w\le d_\alpha$, if $f(i)=f(j)$ at $w$ then their restrictions agree at the vertex labelled by $i$ in interval $\alpha$. There the first value holds, so $j=i$. This argument uses arbitrary generalized $i,j$ and applies after all changes of base. Hence $\Col(f)$ is impossible at these $w$. At every $w>d_\alpha$ the value $q(w)$ holds by persistence from $s$. Every point is comparable with the delimiter and the rank split is decidable. We have verified the implication of~\eqref{collision} on the whole cone, giving the required local witnesses for $J(q)$.

\smallskip\noindent\emph{From a function to an eventual witness.}
Restrict instead to the truth subobject of $J(q)$. First take a cover there on which the function $f$ exists and the implication holds. Split according to the ordinal block of $t$ and then take a jointly epimorphic family \emph{from} members of the generating family in~\eqref{size} onto each piece. Denote one of these new contexts by $V$. We have a fixed lower index $\beta_0$ with $t\le d_{\beta_0}$ on $V$. We use the bound on $\Sub_\E(V)$, without assuming a corresponding bound for an arbitrary slice context, or that $V$ is projective.

Index the distinguished sections of $I_\E$ by $i_a$ for $a\in A_*$, $|A_*|=\beth_3$. For each $a$, $f(i_a)$ classifies a persistent subobject $F_a$ of the cone over $V$. Define
\begin{equation*}
              P_{a,\beta}=F_a(d_\beta)\ \in\Sub_\E(V)
                          \qquad(\beta\ge\beta_0)\,.
\end{equation*}
This increasing chain has at most $\beth_2$ values. The least occurrences of all attained values are bounded below $\kappa$ by regularity. Past this bound the chain is constant, since any later value occurred earlier. Let $P_a$ be that constant value. This is an external argument in sets. There are $a\ne b$ with $P_a=P_b=P$ by~\eqref{size}. Choose $\gamma$ beyond the two stabilization bounds.

We now check equality of truth values, which is stronger than agreement at the delimiter. Write $\pi:B_{d_\gamma}\to\Dg V$ for the projection. For $c=a,b$ one has
\begin{equation}\label{wholecone}
                 F_c|_{B_{d_\gamma}}=\pi^*(\Dg P)\,.
\end{equation}
Indeed take any $h:W\to V$ and any $w\ge d_\gamma$ over $W$. Locally on $W$ it has a fixed block, hence $d_\beta\le w\le d_{\beta+1}$ for some $\beta\ge\gamma$. Then
\begin{equation*}
            h^*P_{c,\beta}\ \le\ F_c(w)\ \le\ h^*P_{c,\beta+1}
                        \qquad\text{in }\Sub_\E(W)\,.
\end{equation*}
The two bounds are $h^*P$. Descent gives the assertion over $W$, and generalized elements give~\eqref{wholecone}. Consequently $f(i_a)=f(i_b)$ at $d_\gamma$ by~\eqref{powercone}. Their indices are still apart, as the zero equalizer is preserved under restriction. Thus $\Col(f)$ holds at that delimiter, and the implication yields $q(d_\gamma)$. This witnesses $\ev_t(q)$ on $V$. Only the conclusion needs to descend, so the two indices and the delimiter can vary from one covering piece to another.
\end{proof}

In particular the formula
\begin{equation*}
        \Fix(a)=(J(a)\to[a])
\end{equation*}
picks out exactly the constant upsets on the current cone. Indeed, at $t$ the implication gives $\ev_t(a)\to a(t)$, so for every $s\ge t$,
\begin{equation*}
 a(t)\le a(s)\le\ev_t(a)\le a(t)\,.
\end{equation*}
Conversely a constant upset satisfies the implication at every stage. For any predicate $P$, the notation $J(P)$ means applying~\eqref{collision} to its classifying truth value.

\section{Recovering the order and the tables}\label{read}
A truth value in the diagram topos describes an upset of a cone. In the base, the completely join-prime upsets are exactly the principal ones. This suggests a definition of the points of the cone, but it requires quantifying over families of upsets \emph{at the present stage}. We first recover this local quantification. Once the points have been identified, finite counts will recover the tables.

\subsection{Recovering evaluation at the current stage}
Write $u\preceq w$ for the ordinary implication $[u]\to[w]$. At $t$ this tests inclusion of the corresponding upsets on the entire cone. Define
\begin{equation*}
 \Mx(u)=\forall w\in\Omega\ \exists a\in\Omega\ \Big(\Fix(a)\wedge (a\preceq w)\wedge
               \big([w]\to([a]\vee[u])\big)\Big)\,.
\end{equation*}
Let $m_t$ denote the upset of all $s>t$ on $B_t$. Its value at $t$ is bottom. It is preserved under horizontal base change. For a strict vertical successor $s$ we have $m_t|_s=\top$, whereas $m_s$ is bottom at $s$. This is why the formula below quantifies again over a new truth value.

\begin{lemma}[Strict future]\label{puncture}
At $t$, $\Mx(u)$ holds precisely when $m_t\preceq u$. Let $G(v,\bar c)$ be an ordinary formula. Put $P_t(\bar c)=(t\ts G(m_t,\bar c))$ in the base. Suppose for all generalized $s\ge t$ that $P_t(\bar c)\to P_s(\bar c|_s)$. Then the formula below has exactly the value $P_t(\bar c)$ at $t$.
\begin{equation}\label{sandwich}
 \forall u:\Omega\ \Big(\Mx(u)\to\exists v:\Omega\ \big(\Mx(v)\wedge (v\preceq u)\wedge G(v,\bar c)\big)\Big)\,.
\end{equation}
\end{lemma}
\begin{proof}
Assume $m_t\preceq u$. For each generalized $s\ge t$ and $w$ over its cone choose $a$ constant with value $w(s)$, the truth subobject in the current base context. It satisfies $\Fix$ by Lemma~\ref{coll}. Persistence gives $a\preceq w$. At each $l\ge s$ we have either $l=s$, when $w(l)$ entails $a(l)$, or $l>s$, when $m_t(l)$ and thus $u(l)$ hold. This verifies the last implication. Conversely, instantiate $\Mx(u)$ at $t$ with $w=m_t$. Each local witness $a$ is constant on its cone and $a(t)$ is bottom since $a\preceq m_t$. Thus $a$ is bottom throughout that cone. The last implication yields $m_t\preceq u$ locally, hence on the original context.

For~\eqref{sandwich} use $u=m_t$ at $t$. Every local witness $v$ satisfies $m_t\preceq v\preceq m_t$. Equality of the upsets gives $G(m_t,\bar c)$ by substitution and descent. Conversely, work under $P_t(\bar c)$. To verify the nested universal and implication take any $s\ge t$, $u$ at $s$, and any $l\ge s$ where $\Mx(u|_l)$ holds. Use the \emph{new} witness $v=m_l$ there. We have $v\preceq u|_l$, and $G(m_l,\bar c|_l)$ holds by the assumed persistence. This tests both quantifiers in all base contexts. No decision of $u(t)$, and no persistence of $G$ at arbitrary choices of $v$ beyond the stated condition, is required.
\end{proof}

\subsection{Local quantification and traces}
Write $\Up$ for the object of upsets and put $O_t=(\Omega_\F)_t=\Up(K_{\ge t})$. The local language has individual sorts $N,O_t$, their products, and relation variables on those products. It is interpreted in $\E$ over the generalized stage $t$. We translate it into the ordinary typed language of $\F$, using the distinguished free argument $v:\Omega$.
\begin{itemize}
\item The local sorts $N,O_t$ become the natural numbers and truth values of $\F$. Use ordinary equality on these sorts. In particular equality of two elements of $O_t$ is equality of the entire upsets, or mutual ordinary inclusion. The local order atom on $O_t$ is the \emph{unmodified} formula $u\preceq w$. Arithmetic on $N$ is unchanged.
\item For a relation variable on $X_t$ use a variable of type $\Pow_\F X$. It occurs only in membership atoms of the form $\bar a\in B$, with $\bar a$ a tuple of individual variables or terms. In particular such a variable does not occur inside an ordinary test depending on its future extension.
\item We also allow the ordinary test $J(n\in C_l)$, where $C_l$ is a fixed diagram argument of type $\Pow_\F(\Dg N)$. This test can depend on the entire future of $C_l$. The local relation quantifiers never bind $C_l$.
\item Translate $\bot,\top,\wedge,\vee,\exists$ without a change of connective. For translations $C,D$ of the subformulas use
\begin{equation}\label{local}
        C\to_{\loc}D\ \equiv\ C\to(D\vee[v]),\qquad
        \forall_{\loc}x\,C\ \equiv\ \forall x\,(C\vee[v])\,.
\end{equation}
Expand guards, negation, equivalence and unique existence before translating. For example, $\exists!x\,H(x)$ expands to $\exists x\,(H(x)\wedge\forall y\,(H(y)\to y=x))$ for an individual sort. The translation leaves the implication inside $\preceq$ and the entire test $J(n\in C_l)$ untouched.
\end{itemize}

\begin{lemma}[Local evaluation and relation traces]\label{traces}
At $v=m_t$ the translation computes exactly the intuitionistic interpretation of this local language in the base. Local quantifiers over relations range over all subobjects of the indicated fibres, also in arbitrary parameter contexts.
\end{lemma}
\begin{proof}
For any diagram $X$, restriction to the current stage defines a trace map
\begin{equation*}
       (\Pow_\F X)_t\longrightarrow \Pow_{\E/U}(X_t),
          \qquad B\longmapsto B(t)
\end{equation*}
in the base slice over $t:U\to K$. By~\eqref{powercone} this map has a section. Given $H\hookrightarrow X_t$ put, at $s\ge t$,
\begin{equation*}
             H^+(s)(y)\ \longleftrightarrow\ \exists x\in X_t\,\big(H(x)\wedge x|_s=y\big)\,.
\end{equation*}
Composition proves persistence and the identity transition gives $H^+(t)=H$. This formula works in the presence of a generic $H$, commutes with all changes of base, and needs no injectivity of the transitions. The section is only asserted at a fixed stage.

Induct on local formulas. The atomic interpretations have the required values by definition, in particular by the trace condition for relation variables. In~\eqref{local} the extra disjunction is automatic at every strict successor. At $t$ its second disjunct is bottom. Since a comparable pair splits as equality or strict rank increase, Lemma~\ref{diagsem} now gives the base implication and universal, with all horizontal changes retained. The existential and the other connectives already have their base clauses. In each relation quantifier case the induction hypothesis makes the matrix depend only on the trace. The split surjection just proved permits both universal and existential quantification over all traces.
\end{proof}

\paragraph{Why traces matter.}
The trace restriction is necessary. In a two-stage chain over sets a relation on a singleton may be empty at both stages, or empty at the first stage and full at the second. The two initial traces agree but the two elements of the power object differ there. Consequently unrestricted equality of such relation variables would invalidate the translation. Equality of individuals of sort $O_t$ is deliberately tested as equality of upsets.

\subsection{Points as principal upsets}
In the following local formulas use the atom $\preceq$ above for the order of $O_t$. For a relation variable $B$ on $O_t$ write
\begin{equation*}
\begin{aligned}
 \mathrm{Ub}(B,w)&=\forall b\,(b\in B\to b\preceq w),\\
 \mathrm{Sup}(B,w)&=\mathrm{Ub}(B,w)\wedge
       \forall a\,(\mathrm{Ub}(B,a)\to w\preceq a),\\
 \Prn(p)&=\forall B\,\forall w\,
    \big((\mathrm{Sup}(B,w)\wedge p\preceq w)
                    \to\exists b\,(b\in B\wedge p\preceq b)\big)\,.
\end{aligned}
\end{equation*}
All displayed logical operations here, except the internal implication inside the atom $\preceq$, are local. In particular we take the supremum of the current trace by its order property.

\begin{lemma}[Principal upsets]\label{primes}
The elements satisfying $\Prn$, with reverse inclusion, form a copy of $K_{\ge t}$ in the base, by $s\mapsto{\uparrow}s$.
\end{lemma}
\begin{proof}
Suprema of families of upsets are unions. If $\uparrow s$ is contained in such a union, membership of $s$ gives a member of the family containing $\uparrow s$. Conversely, for $p$ with $\Prn(p)$ take the family of all $\uparrow s$ with $s\in p$. This is an internal image, among the families allowed by Lemma~\ref{traces}, and its union is $p$. The defining condition yields $s\in p$ with $p\subseteq{\uparrow}s$, so equality holds. The empty family excludes the empty upset. The order claim follows by evaluating principal upsets at their generating elements. Antisymmetry gives uniqueness of the point. Thus the map is monic and internally onto, which gives an actual isomorphism in the slice without choosing representatives. This argument is intuitionistic.
\end{proof}

\subsection{Reading the relation rows}
Work on the points of Lemma~\ref{primes}. Use their recovered order, write $a<b$ if $a\le b$ and $\neg(b\le a)$, and write $a\lessdot b$ if $a<b$ with no strictly intermediate point. Define $\Cut(d,d')$ to say that there are paths of cover edges of lengths both two and four from $d$ to $d'$.

\begin{lemma}[Consecutive delimiters]\label{cuts}
In any current cone, $\Cut$ holds exactly of pairs of consecutive delimiters visible in the cone.
\end{lemma}
\begin{proof}
Between comparable endpoints in a cone no intermediate point has been lost. The cover edges are precisely the listed edges of Section~\ref{blocks}. Indeed inside an interval a skipped level on a long arm has an intermediate point by incidence and the mandatory tags and leaves. The short arm has its two indicated edges. Across intervals, a strictly intermediate delimiter witnesses failure to be a cover whenever one lies between the endpoints. A limit delimiter has no immediate predecessor. These checks use rank comparisons and actual incidence witnesses for comparable points.

Inside one interval the long paths are graded, and the short arm shares only its two endpoints with them. Thus different lengths two and four occur together exactly between the two delimiters. If a length-two path crosses a strictly intermediate delimiter, that delimiter must be its middle point. Every cover path between those endpoints passes through it, and the endpoints are adjacent to it on each side. All such paths have length two. This proves the converse as well. The case split uses the ordered block indices and the disjoint types of nodes, never a decision of membership in a table.
\end{proof}

We give the remaining formulas explicitly to fix the scope of the ordinary and local operations. From now to the end of the definition of~\eqref{row} every order quantifier over points abbreviates a local quantifier over $O_t$ guarded by $\Prn$. For example $\exists a$ over points expands to $\exists a:O_t\,(\Prn(a)\wedge \cdots)$. The order $a\le b$ on these points is the ordinary atom $b\preceq a$. Define
\begin{equation*}
 \vertex(d,a,d')\ \equiv\ d\lessdot a\ \wedge\ \exists b,c\,(a\lessdot b\wedge b\lessdot c\wedge c\lessdot d')\,.
\end{equation*}
For $b,d'$ let $L_{b,d'}(c)$ on the whole sort $O_t$ say $\Prn(c)\wedge b\lessdot c\wedge c\lessdot d'$. For $m\in N$ let $\operatorname{Count}(b,d',m)$ assert existence of a local relation $H$ on $N\times O_t$ satisfying
\begin{align*}
 &\forall n:N\,\forall c:O_t\,\big(H(n,c)\to n<m\wedge L_{b,d'}(c)\big),\\
 &\forall n:N\,\big(n<m\to\exists!c:O_t\,H(n,c)\big),\\
 &\forall c:O_t\,\big(L_{b,d'}(c)\to\exists!n:N\,H(n,c)\big)\,.
\end{align*}
Both occurrences of uniqueness use equality of individuals, and $H$ occurs only through membership. This expresses existence of a bijection. Put
\begin{equation*}
 \Tag_{d'}(a,m)=
    \exists b\,\big(a\lessdot b\wedge
                         \operatorname{Count}(b,d',m)\big)\,.
\end{equation*}
Under $\Cut(d,d')$ and $\vertex(d,a,d')$ the immediate successors of $a$ are precisely its tags. Each fibre $L_{b,d'}$ of such a tag is its full finite set of private leaves. If that tag has $p$ leaves, the displayed count holds exactly when $p=m$. Indeed a bijection between finite initial segments forces equality of their lengths intuitionistically. If either segment is empty, surjectivity or totality forces the other to be empty. In the nonempty case, exchange the image of the last element with the last element of the codomain and restrict to a bijection of the remaining segments. This uses decidable equality only for natural numbers, and induction proves the claim.

For the letter $R$ of arity $k$ and index $r$ define $G_R(v,\bar C)$ as the translation by~\eqref{local} of
\begin{equation}\label{row}
\begin{aligned}
 \exists d,d',a\ \bigg(&\Cut(d,d')\wedge\vertex(d,a,d')\wedge
                      \Tag_{d'}(a,2r+2)\\
     &{}\wedge\bigwedge_{l<k}\ \forall n:N\ \Big(\Tag_{d'}(a,2\langle l,n\rangle+3)
                     \leftrightarrow J(n\in C_l)\Big)\bigg)\,.
\end{aligned}
\end{equation}
Here $C_l$ has type $\Pow_\F(\Dg N)$. In the second line the equivalence and quantifier are local, while $J(n\in C_l)$ is a single ordinary test. The empty conjunction is true. Write $\delta_R(\bar C)$ for~\eqref{sandwich} with matrix $G_R$. The construction is effective. In particular the arity-dependent conjunction is finite, and the pairing function is arithmetic.

\begin{theorem}[Parameter-free table interpretation]\label{code}
For the order built from the tables $T_R$ on $Y=\Pow_\E(N)$, define $\rho$ by eventual membership.
\begin{equation*}
  \rho:\Pow_\F(\Dg N)\longrightarrow\Dg Y,\qquad
  n\in\rho_t(C)\quad\longleftrightarrow\quad
                   (\exists s\ge t)\ n\in C(s)\,.
\end{equation*}
This is a split epimorphism. For each $R$ of arity $k$, the subobject defined by $\delta_R$ is $(\rho^k)^*(\Dg T_R)$.
\end{theorem}
\begin{proof}
The right side in the definition of $\rho$ is the image of a subobject under projection in the base. It commutes with arbitrary base change. Directedness gives $\rho_s(C|_s)=\rho_t(C)$ for $s\ge t$, since a witness and $s$ have a common later point. The section sends $Z\in Y$ to the constant family with value $Z$.

Fix now $t:U\to K$, with generalized arguments $\bar C$. First work in the local language at $v=m_t$. By Lemmas~\ref{traces}--\ref{cuts} its points are exactly the points of the current cone, and its detected intervals are actual full successive intervals. A vertex with a tag having $2r+2$ leaves must be a row for $R$. The special $I_\E$ vertices have only a one-leaf tag. Each row for a letter of index $r'$ has exactly one tag with a positive even count, namely $2r'+2$. Use injectivity of the numerical coding. For such a row $(R,\bar Z)$, the following equivalence is an equality of predicates in the base.
\begin{equation}\label{odd}
          \Tag_{d'}(a,2\langle l,n\rangle+3)
                \quad\longleftrightarrow\quad n\in Z_l
                     \qquad(l<k)\,.
\end{equation}
From right to left use the tag indexed by this membership and its numbered leaves. From left to right take a local tag witness. The count excludes the mandatory tag, and equality of the odd counts determines the pair $(l,n)$ of its data tag. The definition of the indexing subobject then gives $n\in Z_l$, which descends. There is no use of a decision whether a prospective data tag exists.

By Lemma~\ref{coll} the other side of the local equivalence in~\eqref{row} has value $n\in\rho_t(C_l)$. Hence that line is precisely the requirement $Z_l=\rho_t(C_l)$ for each coordinate, by extensionality of $\Pow_\E(N)$ in the base slice. A witness to~\eqref{row} therefore yields $T_R(\rho_t\bar C)$ locally, hence in the original context. Conversely, restrict to the subobject of $U$ where $T_R(\rho_t\bar C)$ holds. After splitting the stage index one can use a whole later interval. Its vertex summand $T_R$ contains the given row, and~\eqref{odd} supplies the equivalences. This proves both inclusions of subobjects
\begin{equation}\label{testatt}
        (t\ts G_R(m_t,\bar C))=T_R(\rho_t\bar C)
                 \quad\text{in }\Sub_\E(U)\,.
\end{equation}
For $k=0$, the summand is the subterminal $T_R$ itself. The same reasoning reads its truth value, including when it is dense and proper. Repeated arguments also impose no additional condition.

Finally, the right side of~\eqref{testatt} is invariant along vertical arrows by naturality of $\rho$. This verifies, before invoking it, the persistence hypothesis of Lemma~\ref{puncture}. That lemma replaces $G_R(m_t,\bar C)$ by the single formula $\delta_R(\bar C)$ at all stages. The resulting equality of generalized predicates proves the asserted equality of subobjects.
\end{proof}

The tables and the ordinal $\kappa$ determine the model. The formulas $\delta_R$ refer to neither. All their auxiliary variables, including the two truth values in~\eqref{sandwich}, are bound. This distinction is essential for a nullary letter.

\section{From diagrams to set theory}\label{finish}
Only two sorts of conclusions will be needed from $\IZF$. One quantifies over relation tables on $\pow(\omega)$. The other uses the formulas $\delta_R$ to define relations on the same set. Both are sentences of finite type, although their proofs in $\IZF$ may quantify over arbitrary sets.

\subsection{Material soundness for finite types}
We give the part of the Fourman--Hayashi interpretation~\cite{Fourman,Hayashi,Streicher} needed for this passage. We work first with a fixed derivation. Section~\ref{meta} treats the quantification over derivations.

\begin{lemma}[Finite types in the material hierarchy]\label{material}
Let $B$ be a finite typed sentence over the natural numbers and a singleton, using products, power objects, subtypes defined by previously formed typed formulas, and function objects. Equality compares terms of the same type. Membership relates a term of type $X$ to one of type $\Pow X$. Allow comprehension, evaluation and the usual operations of arithmetic. Interpret the types in set theory by $\omega$, a singleton, tuple codes, power sets, Separation and graphs of functions. If $\IZF$ proves this reading of $B$, then $B$ holds internally in every Grothendieck topos.
\end{lemma}
\begin{proof}
Present $\mathcal G$ as sheaves on a small site. Use section sets and restriction maps as codes for sheaves, and represent subobjects by subsheaves. Power objects can be formed from subsheaves over the sheafified representables, and colimits by sheafifying presheaf colimits. With these fixed constructions the recursion up to any given ordinal is a set recursion. Its restrictions agree by uniqueness.

\smallskip\noindent\emph{Names and formulas.}
Form by external recursion
\begin{equation*}
 W_0=0,\qquad W_{\alpha+1}=\Pow_{\mathcal G}(W_\alpha),\qquad
 W_\lambda=\operatorname*{colim}_{\alpha<\lambda}W_\alpha
                                  \quad(\lambda\text{ a limit})\,.
\end{equation*}
The initial inclusion is monic. From $W_\alpha\hookrightarrow W_{\alpha+1}$ obtain $W_{\alpha+1}\hookrightarrow W_{\alpha+2}$ by direct image, which is injective on subobjects in every slice. At a limit $\lambda$, the inclusions $W_\alpha\hookrightarrow W_\lambda$ induce compatible monomorphisms $W_{\alpha+1}\hookrightarrow\Pow_{\mathcal G}(W_\lambda)$ by the same construction. Their filtered union is monic because filtered colimits in a Grothendieck topos preserve finite limits. The successor stages are cofinal below $\lambda$, giving the required inclusion of $W_\lambda$. We use these inclusions implicitly. Elements of a limit stage locally come from earlier stages. A generalized name $a:U\to W_{\alpha+1}$ is a subobject $E_a\hookrightarrow U\times W_\alpha$. Moving it to a later successor stage simply includes this same subobject. Membership is evaluation after moving to a common bound, and equality is equality there. Hence the interpretation does not depend on the bound.

Given a fixed formula with arguments in a given context $U$, interpret the connectives in $\Sub_{\mathcal G}(U)$. For a quantified matrix $C$, let $C_\beta$ be its value with the quantified argument in $W_\beta$, and $\pi_\beta:U\times W_\beta\to U$ the projection. Use
\begin{equation*}
    \bigvee_{\beta\in\mathrm{Ord}}\exists_{\pi_\beta} C_\beta,
    \qquad
    \bigwedge_{\beta\in\mathrm{Ord}}\forall_{\pi_\beta} C_\beta
\end{equation*}
for the existential and universal, respectively. For each fixed matrix the ranges are definable subclasses of a set of subobjects, hence sets. There is no single internal object of all names. Induction on the formula gives compatibility under change of bound and base change. In the quantifier step use base change for the projection adjoints and the fact that inverse image of subobjects has both adjoints and preserves all set-sized joins and meets. These clauses validate intuitionistic first-order inference. In detail, substitution uses the indicated pullbacks. An existential conclusion contains each particular witness image, and a predicate containing all these images contains their join. Dually, a predicate implying every bounded universal implies their meet. The eigenvariable cases follow by using the generic argument on $U\times W_\beta$ at each stage. Quantification bounded by a name $a$ thus uses exactly the ordinary adjoints on $E_a\to U$, since membership already restricts the argument to $E_a$.

\smallskip\noindent\emph{Axiom verification.}
The following checks work in arbitrary contexts. For Extensionality compare the two names as subobjects of a common stage and test membership at the generic element of that stage. The empty subobject gives Empty Set, and the union of the two singleton graphs at a common bound gives Pairing. The element object of a union is the image of the membership relation over the elements of the argument. To see its bound, move the argument to $W_{\alpha+2}$ so that each of its elements is a subobject of $W_\alpha$. The image then lies in $W_\alpha$ over the context. For Separation intersect $E_a$ with the subobject interpreted by the given formula. For Power Set, subobjects of $E_a$ over $U$ are classified by $\Pow_{\mathcal G/U}(E_a)$. Composition with $E_a\hookrightarrow U\times W_\alpha$ gives the monomorphism
\begin{equation*}
 \Pow_{\mathcal G/U}(E_a)\ \hookrightarrow\
 \Pow_{\mathcal G/U}(U\times W_\alpha)\ \cong\
 U\times\Pow_{\mathcal G}(W_\alpha)
\end{equation*}
in the slice. Thus each subset has a material name one stage up, compatibly with a change of context. Conversely any material subset of $a$ lies in its image by inclusion of the corresponding subobjects at a common bound and Extensionality. The full image is the required power set name one stage further on.

For Collection, in a context with $a$ and the other parameters fixed, let $R_\beta\hookrightarrow E_a$ consist of the elements $x$ for which $\exists y\in W_\beta\,C(x,y)$ holds in the stage interpretation. This uses the full interpretation of the matrix. The subobjects $R_\beta$ increase. Their range is a set. The least ordinal of occurrence of each attained value exists, and Replacement bounds those ordinals by some $\eta$. Thus $R_\eta=\bigvee_\beta R_\beta$. On the subcontext where the premise of Collection holds, $R_\eta$ is all of $E_a$. The name at stage $\eta+1$ whose elements are all of $W_\eta$ therefore collects witnesses. Separating from it the $y$ such that $\exists x\in a\,C(x,y)$ gives the strong form of Collection as well. The bound is common to all $x$, while witnesses may still be local.

For set induction restrict the context to where progressiveness holds. External transfinite induction proves the formula at all names of each stage. At a successor, the members lie in the previous stage, including after any change of context. At a limit, use the joint epimorphism from the earlier stages. This proves the required universal by the meet clause. Finally the finite von Neumann numerals give disjoint copies of $\one$ in $W_\omega$ by finite induction on their membership diagrams. Their coproduct is a subobject of $W_\omega$ and is the natural numbers object. The name for this subobject is inductive, verifying Infinity, and is contained in every inductive set by natural number induction. It represents the material $\omega$.

\smallskip\noindent\emph{Finite types.}
Under the Power Set identification, $\pow(\omega)$ has element object $\Pow_{\mathcal G}(N)$ and $\pow(\{0\})$ has element object $\Omega_{\mathcal G}$. In the latter identification, $0\in u$ is the proposition classified by $u$. The same argument applies at each successive power type. Ordered pairs have a bounded code by Pairing. The Kuratowski code is injective intuitionistically. Indeed, intersecting the members of the pair recovers the singleton of its first coordinate, and taking their union recovers the unordered pair of coordinates. Once the first coordinate agrees, equality $\{x,y\}=\{x,z\}$ implies $y=z$ by disjunction elimination on $y\in\{x,z\}$ and $z\in\{x,y\}$. The image of the code thus realizes the product.

Separation realizes subtypes and comprehension. A total single-valued relation projects both monically and epimorphically to its domain, hence is a graph. This identifies the function type and its evaluation map. Recursion on the natural numbers gives the arithmetic operations. These identifications respect equality and membership. Induction on the formation of types and formulas, using the bounded quantifier calculation above, now identifies the interpreted conclusion of the derivation with the internal value of $B$.
\end{proof}

\subsection{One assignment for all sentences}
In the syntax of $\delta_R$ use $\omega$ for the natural numbers, $\pow(\{0\})$ for truth values, and $0\in u$ for $[u]$. The truth value of $P$ is $\{a\in\{0\}:P\}$. The type $I$ is specified by exactly three stable power operations, and all remaining quantifiers in the construction have the indicated finite types. Read the formulas by Lemma~\ref{material}. Set
\begin{equation}\label{theta}
       \theta_R(x_0,\ldots,x_{k-1})=
           \delta_R(x_0\cap\omega,\ldots,x_{k-1}\cap\omega)\,.
\end{equation}
For a nullary symbol just take the closed formula $\delta_R$. For example, a unary input tests the single coordinate $0$ via the odd counts $2\langle 0,n\rangle+3$. The agreement requirement uses $J(n\in x_0\cap\omega)$ for each $n$, with no extra variable naming the row. For higher arities one uses the same vertex for all coordinates. The only numerical data depending on $R$ are the symbol index and its arity. To eliminate a defined term $t$ in an atomic formula $P(t)$ use $\exists y\,(\Gamma_t(y)\wedge P(y))$, where $\Gamma_t$ is its unique defining graph, and take $y$ fresh. Work from the innermost terms outwards and expand the type guards. This yields a computable assignment in $\{\in,=\}$ with precisely the permitted argument places.

Let $A[\delta]$ be the typed sentence on $\pow(\omega)$ with the displayed relations. By the surjection $x\mapsto x\cap\omega$, $\IZF$ proves the equivalence of $A^\theta$ and the set reading of $A[\delta]$. Thus every use of material soundness below has a bounded typed conclusion, even when the input proof has used unbounded quantification.

\subsection{Proof of the characterization}
The two maps of the construction now occur in a single composite in $\F$,
\begin{equation*}
   \Pow_\F(\Dg N)\ \xrightarrow{\ \rho\ }\ \Dg\Pow_\E(N)\ \xrightarrow{\ \Dg r\ }\ \Dg D\,.
\end{equation*}
The first map takes eventual membership in a varying subset. The second interprets a subset from the base as an element of the original model. We use equality-free formulas at both steps.

\begin{proof}[Proof of Theorem~\ref{main}]
Use the particular $\E,D$ of Corollary~\ref{conservative} and the epimorphism $r:Y=\Pow_\E(N)\twoheadrightarrow D$ of Theorem~\ref{epi}. Take $T_R$ on $Y$ to be the pullback of the interpretation of the primitive relation $R$ on $D$ along $r$. For the sentence $A$ this gives
\begin{equation}\label{baseeq}
       \E\models A(Y,T)
       \quad\Longleftrightarrow\quad
       \E\models A^D
       \quad\Longleftrightarrow\quad \Th\vdash A\,.
\end{equation}
The first equivalence follows from Lemma~\ref{pull}. If $\IZF\vdash H_A^\omega$, Lemma~\ref{material} in $\E$ gives the left side of~\eqref{baseeq} directly.

Now assume $\IZF\vdash A^\theta$. Construct $K$ with these tables and form $\F$ as in Section~\ref{internal}. By Lemma~\ref{material} applied in $\F$ we have $\F\models A[\delta]$. By Theorem~\ref{code} and equality-free formula induction along $\rho$ we obtain
\begin{equation*}
          \F\models A(\Dg Y,\Dg T)\,.
\end{equation*}
This is the first-order interpretation on a constant diagram. Evaluation at $d_0$ gives $\E\models A(Y,T)$, so~\eqref{baseeq} gives $\Th\vdash A$. This proves the converse that eliminates parameters.

For each given input derivation, either argument yields in $\ZFC$ the existence of a $\Th$-derivation. Proposition~\ref{uniform} formalizes this step for variable proof codes. The reflection assumption of Section~\ref{intro} then gives both converses uniformly. The implications of Section~\ref{easy} complete the equivalences. Enumerating $\Th$-derivations and retaining their source-language conclusions enumerates $L$.
\end{proof}

\section{Models and fragments}\label{consequences}
\subsection{Power sets as test domains}
\begin{corollary}[Topos semantics]\label{topos}
For $A\in\sig$ the following conditions are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}
\item $A\in L$.
\item In every Grothendieck topos over sets, the finite-type reading of $H_A^\omega$ holds internally.
\item In the topos of Section~\ref{truthsec}, $A$ holds on $Y$ with the tables of~\eqref{baseeq}.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1) to (2), use $\Th\vdash A$. In the given topos, interpret $\Th$ on $\Pow(N)$ by inclusion, union, the empty subset and $e=\{0\}$. The scheme is interpreted by the subobject defined by membership in $x$ and $\neg\neg F$, with the tables as parameters. This proves (2) under universal quantification over the tables, also for tables that vary in a generalized context. Specialization gives (3). For (3) to (1) use~\eqref{baseeq} and Theorem~\ref{main}.
\end{proof}

\begin{proposition}[The size of the base set]\label{finitebase}
Suppose $X$ is a parameter-free definable set whose existence and uniqueness are provable in $\IZF$. If $\IZF$ proves that there is an injection $\omega\to X$, then
\begin{equation*}
      A\in L\quad\Longleftrightarrow\quad \IZF\vdash H_A[X]\,.
\end{equation*}
For each fixed finite ordinal $n$ the reverse implication fails for $X=n$, even in the language of a single binary predicate.
\end{proposition}
\begin{proof}
The forward implication follows from $H_A$. Given an injection $j:\omega\to X$, inverse image $\pow(X)\to\pow(\omega)$ has direct image as a section. Pulling arbitrary tables back along this surjection proves $H_A^\omega$ from $H_A[X]$ in $\IZF$, by Lemma~\ref{pull}. Existential elimination suffices for $j$.

For a fixed $n$, put $m=2^n$ and consider the sentence
\begin{equation*}
 A_n=\forall x_0\cdots\forall x_m\ \left(\bigwedge_{i\le m} R(x_i,x_i)
       \ \to\ \nn\bigvee_{i<j\le m} R(x_i,x_j)\right)\,.
\end{equation*}
Given $x_0,\ldots,x_m\subseteq n$, let $D$ be the conjunction of the finitely many decisions $a\in x_i\vee a\notin x_i$ for $a<n$ and $i\le m$. Intuitionistic logic proves $\nn D$ since double negation preserves finite conjunctions. Under $D$ the $x_i$ have binary characteristic vectors of length $n$. Two vectors agree by the finite pigeonhole principle, and Extensionality gives $x_i=x_j$ for some $i<j$. The diagonal hypotheses then give the indicated disjunction. From $D\to\bigvee_{i<j\le m}R(x_i,x_j)$ and $\nn D$ we obtain the double negation of that disjunction, so $\IZF\vdash H_{A_n}[n]$. This argument makes no finiteness assumption about the entire intuitionistic power set.

In a classical chain of $m+1$ elements take $R$ to be the diagonal, use maximum as join, and interpret $e$ by the greatest element. This structure satisfies $\Th$, since a conditional restriction is always $x$ or $0$, and falsifies $A_n$ on an enumeration without repetitions.
\end{proof}

\subsection{Structured Kripke trees}
A \emph{structured} Kripke model here consists of a rooted tree, a nonempty set $D_t$ at each node, coherent maps $h_{ts}:D_t\to D_s$ for $t\le s$, and persistent relations for the letters of $\Sigma$. The maps may identify elements. Write $a_s=h_{ts}(a)$ for an element from $t$. At each node require a join-semilattice with bottom $0_t$ and $e_t\ne0_t$, with transitions preserving $0,e,\sqcup$. The order predicates are then persistent. Interpret equality by identity at each node and use ordinary intuitionistic forcing, with universal quantification testing all future arguments.

We impose one further condition. For every formula $F$ of the expanded language, parameters at $t$ and element $x\in D_t$, there must exist $y\in D_t$ such that for each $s\ge t$ and $z\in D_s$,
\begin{equation}\label{krcond}
 y_s\le_s z\quad\Longleftrightarrow\quad
 \forall u\ge s\ \big[
   (\forall v\ge u\ \exists w\ge v\ (w\ts F))\ \Longrightarrow\ x_u\le_u h_{su}(z)\big]\,.
\end{equation}
Free parameters in $F$ are transported to $w$. If $x$ occurs there, use its chosen value. The condition is the forcing expansion of~\eqref{scheme}, since $u\ts\neg\neg F$ holds exactly when nodes forcing $F$ are cofinal above $u$. The outer universal over $s,z$ also tests all futures needed for both directions of the biconditional. The semilattice axioms are equivalent to the stated pointwise laws and preservation, because they are universally closed conjunctions of implications between atomic conditions, including the requirement that $e$ never becomes $0$.

\begin{theorem}[Kripke characterization]\label{kripke}
A sentence $A\in\sig$ is in $L$ iff every countable structured tree as above forces $A$ at its root. One may require all domains to be countable as well.
\end{theorem}
\begin{proof}
Soundness follows from~\eqref{krcond} and Theorem~\ref{main}. We recall the countable model argument to specify exactly what is being used for completeness. If $\Th\nvdash A$, extend $\Th$ to a deductively closed theory avoiding $A$, prime for disjunction and witnessed for existential sentences, in an expanded countable language with a fresh stock of constants.

For the extension step fix a target sentence $B$. Given a set $\Gamma\nvdash B$ in the current language, add an infinite new stock and consider all sentences in the new language in an enumeration with repetitions. When a sentence $C$ can be added without deriving $B$, add it. If it is $\exists x\,H(x)$ also add $H(c)$ with $c$ from the new stock unused in the finite additions, the target and the current sentence. Existential elimination keeps the target underivable. The union still avoids $B$ by finiteness of proofs. Every sentence derivable from the union is included, since rejecting it would yield $B$. If a disjunction belongs but neither disjunct does, the rejection proofs and disjunction elimination yield $B$, a contradiction. All included existentials have witnesses by repetition.

At each resulting node $\Gamma$ make a successor for every closed implication $C\to D$ absent from it by extending $\Gamma,C$ while avoiding $D$. Also, for every missing $\forall x\,G(x)$ extend $\Gamma$ avoiding $G(c)$ with $c$ fresh, which is possible by generalization. Use a fresh infinite stock beyond the language of the premise and target each time. Iterate at finite depths. All nodes are consistent, all languages are countable, and the tree has countably many nodes.

At a node take the closed terms modulo the equalities in its theory. Extension sends a term class to its new class. Congruence makes functions and predicates well defined. Induction gives forcing exactly for members of each node theory, using primeness and witnesses at that node, and the prescribed successors for the negative directions of implication and universal quantification. For parameters use representing closed terms. Consequently every node forces $\Th$, but the root fails $A$. In particular the constructed diagram satisfies~\eqref{krcond}. This proves the converse.
\end{proof}

\paragraph{Increasing domains.}
If one prefers inclusions as transition maps, replace $D_t$ by the set $\widetilde D_t$ of all pairs $(u,a)$ with $u\le t$ and $a\in D_u$. The maps $q_t(u,a)=h_{ut}(a)$ are onto, and $q_s|_{\widetilde D_t}=h_{ts}q_t$ for $s\ge t$. Pull back the source predicates along these maps. Induction on equality-free formulas preserves forcing, using surjectivity at each future node for the universal quantifier. This retains countability. The semilattice operations belong to the quotients $D_t$. The fork in Section~\ref{strict} shows why the restriction on valuations matters.

\subsection{The two strict inclusions}\label{strict}
Write $\IQC$ and $\CQC$ for intuitionistic and classical predicate logic in the equality-free language. We recover $\IQC\subsetneq L\subsetneq\CQC$. The first inclusion follows from the substitution rule. For the second, if a nonempty classical structure on $X$ refutes $A$, take a surjection from $\pow(X)$ onto $X$ mapping each singleton to its member and other sets to a fixed element. Pull back the relations. The usual inclusion order and union, with $e=X$, satisfy $\Th$ classically, and the pulled-back structure refutes $A$ by Lemma~\ref{pull}. For strictness on the classical side take the two-node chain with the two-element semilattice at the terminal node and the same semilattice and identity transition at the root. Let a nullary letter $p$ hold only at the terminal node. At the root $\neg\neg F$ is equivalent to truth of $F$ at the terminal node and hence has the same value at both nodes for any fixed parameters. Thus one can take $y=x$ or $y=0$ according to that terminal truth in~\eqref{krcond}. The root fails to force $p\vee\neg p$.

For the other strict inclusion, consider the selection principle~\eqref{selection} in the introduction. On a fork with two terminal nodes take constant domain $\{0,1\}$, let $R$ hold only of $0$ and $S$ only of $1$ throughout, and force $p$ only at the left terminal. A witness at the root would have to be $0$ at the left terminal and $1$ at the right terminal, although both transitions are identities. This refutes~\eqref{selection} in ordinary intuitionistic predicate logic.

The witness in the introduction gives a finite form of selection. Let $P_i$ be formulas independent of the variables $\bar z$, and let $F_i(\bar z)$ have a common tuple of argument places. Take $\bar x$ fresh. The universal closure of
\begin{equation*}
 \left(\bigwedge_{i<j<m}\neg(P_i\wedge P_j)
    \ \wedge\ \bigwedge_{i<m}\exists\bar x\,F_i(\bar x)\right)
      \ \longrightarrow\ \exists\bar z\,\bigwedge_{i<m}(P_i\to F_i(\bar z))
\end{equation*}
belongs to $L$ for every finite $m$ and equality-free source formulas. Given witnesses $\bar a_i$, put $z_l=\bigsqcup_{i<m}(a_{i,l}\mid\nn P_i)$. Under $P_i$ the $i$th term equals $a_{i,l}$ and all others vanish. Thus each guard recovers the entire tuple chosen for it.

\begin{corollary}[Subtheories]\label{fragments}
Let $T$ be an intuitionistic set theory all of whose theorems are theorems of $\IZF$. If $T$ proves Extensionality, Pairing, binary union and full Separation, then
\begin{equation*}
       \QL(T)=L^\#(T)=L\,,
\end{equation*}
where the first two logics use the two substitution conventions of Section~\ref{intro}. In particular the conclusion holds with Replacement in place of Collection.
\end{corollary}
\begin{proof}
Separation on any set with the predicate $\bot$ gives the empty set. Hence the interpretation of $\Th$ on all sets in Section~\ref{easy} works in $T$, giving
\begin{equation*}
 L\subseteq L^\#(T)\subseteq\QL(T)\subseteq L\,.
\end{equation*}
For the last assertion use Collection and Separation in $\IZF$ to derive Replacement.
\end{proof}

\section{Effective bounds and a binary language}\label{effective}
The assignment $\theta$ is fixed once the symbols have been numbered. This gives a bound on the depth of the formulas used in substitution for each finite vocabulary. The bound must depend on the vocabulary. One binary symbol already suffices for the full computational complexity of the logic.

\subsection{Depth of substitutions}
Measure depth after expanding abbreviations in $\{\in,=\}$, with atomic formulas of depth zero and each connective or quantifier adding one to the maximum depth of its arguments. Use a fixed finite basis of connectives of arity at most two.

\begin{proposition}\label{depth}
For each finite signature $\Sigma_0\subseteq\Sigma$ there is a computable bound $d(\Sigma_0)$ such that an equality-free sentence over $\Sigma_0$ belongs to $L$ if and only if all its parameter-free substitutions of depth at most $d(\Sigma_0)$ are provable in $\IZF$. No single bound works for all finite signatures, even if they consist only of nullary letters.
\end{proposition}
\begin{proof}
Take the maximum of the expanded depths of $\theta_R$ for $R\in\Sigma_0$, or zero for the empty signature. One of the tests is then the assignment in Theorem~\ref{main}.

Fix a proposed uniform bound $d$. Up to renaming bound variables, there are only finitely many closed formulas of depth at most $d$ in the pure set language. Indeed the syntax tree has bounded size, and each variable occurrence points to one of its ancestor binders. Choose $m\ge2$ larger than this finite number. Every test of depth at most $d$ passes the sentence
\begin{equation*}
                   \bigvee_{i<j<m}(p_i\leftrightarrow p_j)
\end{equation*}
because two of the substituted formulas agree up to renaming.

Take a rooted tree with $m$ leaves immediately above its root. At the root use $\pow(m)$, at leaf $i$ use $\pow(\{i\})$, and restrict by intersection. Use union for join and the whole underlying set for $e$ at each node. Force $p_i$ only at leaf $i$. To check~\eqref{krcond}, let $U$ be the set of leaves forcing $F$ with the transported parameters. At the root take $y=x\cap U$. Each leaf in $U$ requires exactly its own coordinate of $x$ in the upper bound. The root itself forces $\nn F$ precisely when $U=m$, in which case the resulting root condition is already the conjunction of the leaf conditions. At a leaf take $x$ or $0$ according to the truth of $F$. Thus the tree is structured, yet no two letters are equivalent at the root.
\end{proof}

\subsection{Computational complexity}
\begin{theorem}\label{complexity}
Membership in $L$ is $\Sigma^0_1$-complete under computable many-one reductions, even for sentences in a fixed language with one binary predicate.
\end{theorem}
\begin{proof}
Theorem~\ref{main} gives the upper bound. We first describe a reduction with a variable signature, retaining the sentences for use in Section~\ref{meta}.

For an explicit lower bound use the halting problem for finite counter programs with increment and zero-test/decrement instructions, with all registers initially zero. This halting problem is $\Sigma^0_1$-complete. To recall the simulation, a tape may be represented by two stacks and the current symbol, with the latter in finite control. Represent a stack by a numeral in a fixed base with positive symbol digits, the top digit least significant and zero the empty stack. A push multiplies by the base and adds the digit. A pop divides by the base keeping the remainder in finite control, returning a blank on an empty stack. These operations are loops of unit increments and conditional decrements with temporary registers. An input can be included in the finite initialization code.

Use a unary predicate $Z$, a binary successor predicate $B$ and a predicate $C_l$ of arity the number of registers for each instruction label $l$. The antecedent consists of
\begin{equation*}
 \exists u\,Z(u),\qquad \forall u\exists v\,B(u,v),\qquad
 \forall u\,(Z(u)\to C_{\rm start}(u,\ldots,u))
\end{equation*}
and the following universally closed rules. For increment of register $i$ from label $l$ to $l'$ use
\begin{equation*}
 C_l(\bar x)\wedge B(x_i,y)\ \to\ C_{l'}(\bar x[i:=y])\,.
\end{equation*}
For a zero branch to $l_0$ and a positive decrement branch to $l_1$ use the two rules
\begin{equation*}
 C_l(\bar x)\wedge Z(x_i)\to C_{l_0}(\bar x),\qquad
 C_l(\bar x)\wedge B(y,x_i)\to C_{l_1}(\bar x[i:=y])\,.
\end{equation*}
Let $A_P$ be the implication from the conjunction of these premises and rules to $\exists\bar x\,C_{\rm halt}(\bar x)$, for the program $P$. A halting run yields an intuitionistic proof. Starting with a $Z$-witness, form a finite $B$-chain as long as the largest register value in the run. Represent each value by the corresponding chain element. Increment moves one step ahead, and decrement reuses the preceding element. The zero branch uses the original witness. Each step therefore yields the next configuration formula. A register has a numerical value in the run, but its representative in the proof need only occupy the corresponding position on the chain. Neither uniqueness of the $Z$-witness nor functionality of $B$ is used.

If $P$ never halts, interpret $Z$ and $B$ on $\mathbb N$ by zero and successor and let $C_l$ consist of precisely the configurations reachable at label $l$. The premises hold and the conclusion fails. This structure extends to a classical model of $\Th$ by using maximum as join and $e=1$. In particular
\begin{equation}\label{machine}
 P\text{ halts}\ \Longrightarrow\ \IQC\vdash A_P,\qquad
 P\text{ does not halt}\ \Longrightarrow\ \CQC\nvdash A_P\,.
\end{equation}

\emph{Encoding by one binary relation.}
For a sentence $A$ with a nonempty list of predicate letters $R_i$ of arities $k_i$, use a fresh binary symbol $E$ (renaming the original symbols if necessary) and fresh variables $d$, $r_i$, and $c_j$ for $j<\max_i k_i$. Relativize the quantifiers of $A$ to $D(x)=E(d,x)$ and replace each original atom $R_i(\bar x)$ by
\begin{equation*}
 \exists w\,\left(E(r_i,w)\wedge
   \bigwedge_{j<k_i}\exists v\,
    \big(E(w,v)\wedge E(c_j,v)\wedge E(v,x_j)\big)\right)\,.
\end{equation*}
The new quantifiers in this display range over the whole domain. Write $A^*$ for the result and let
\begin{equation*}
       A^E=\forall d\,\forall\bar r\,\forall\bar c\,
          \big((\exists x\,D(x))\to A^*\big)\,.
\end{equation*}
An intuitionistic proof of $A$ gives one of $A^E$. Relativize the derivation with $D$-assumptions for its free individual variables, keeping the tag variables fixed. Quantifier introduction and elimination then use the corresponding guards. Any remaining free individuals can be supplied by a witness for $\exists x\,D(x)$.

Given a classical countermodel of $A$, use disjoint sets of vertices for the old elements, the tags $d,r_i,c_j$, the rows $w$ of true tuples and their private coordinate vertices $v_j$. Put an edge $d\to x$ for every old element $x$. Add only the edges
\begin{equation*}
 r_i\to w,\quad w\to v_j,\quad c_j\to v_j,\quad v_j\to x_j
\end{equation*}
for each true row $(R_i,\bar x)$ and its coordinates. An edge from $r_i$ selects a row for $R_i$, and the two incoming edges to $v_j$ select coordinate $j$ of that very row. Thus $D$ and the displayed formulas recover the original structure at these tags, refuting $A^E$. The map $P\mapsto A_P^E$ now gives the desired reduction by~\eqref{machine} and $\IQC\subseteq L\subseteq\CQC$.
\end{proof}

\section{The strength of the uniform characterization}\label{meta}
There are two ways a proof can enter the characterization. A proof in $\Th$ can be translated line by line into proofs in $\IZF$. In the opposite direction the semantic construction proves an existence assertion about proofs. To locate the cost of this asymmetry we first keep the outer proof predicate in the conclusion. We then use the programs of Section~\ref{effective} to measure exactly what it takes to remove it.

\subsection{Proof predicates and the upper bound}
Choose a primitive recursive coding of formulas and derivations with finite certificates. Use arithmetic over $0,S,+,\times,<$, with $S$ denoting successor. Let $\Prf_T(a)$ mean that there is a $T$-proof of the formula with code $a$. We take this predicate in existential form with bounded matrix, including a finite computation trace for the proof check among the witnesses. For an arithmetic code $s$ let $\operatorname{set}(s)$ denote the code of its standard translation into set theory, with number quantifiers restricted to $\omega$. For $a=\ulcorner A\urcorner$ put
\begin{equation*}
   \tau(a)=\ulcorner A^\theta\urcorner,\qquad
   \nu(a)=\ulcorner H_A^\omega\urcorner,\qquad
   q(a)=\ulcorner\Prf_{\Th}(\bar a)\urcorner\,.
\end{equation*}
Here $\bar a$ is a numeral. The code $q(a)$ belongs to arithmetic. Write $\npr_{\Th}(a)=\operatorname{set}(q(a))$ for its translation into the language of set theory. These operations are primitive recursive, using the explicit numbering of letters and the finite expansions in Sections~\ref{read} and~\ref{finish}. In statements about codes, $a$ ranges over codes of equality-free source sentences.

Let $\RFN_{\Sigma^0_1}(\ZFC)$ denote the single arithmetic assertion that each arithmetical $\Sigma^0_1$ sentence provable in $\ZFC$ is true. We use codes of existential blocks followed by bounded arithmetic matrices, with the usual partial truth definition on this class. Thus with $\operatorname{True}_{\Sigma^0_1}$ denoting partial arithmetic truth the assertion is
\begin{equation*}
  \forall s\in\operatorname{Sent}_{\Sigma^0_1}\,
  \big(\Prf_{\ZFC}(\operatorname{set}(s))\to\operatorname{True}_{\Sigma^0_1}(s)\big)\,.
\end{equation*}
We suppress $\operatorname{set}$ inside proof predicates when the arithmetic reading is unambiguous.

The arithmetization of $A\in L^\#$ quantifies over a parameter count and a code for a list of formulas, in the order of the distinct letters of $A$. For every list with the prescribed free variables it requires a proof in $\IZF$ of the universal closure of the substitution instance. The clause for $L$ sets the parameter count to zero.

\newpage
\begin{theorem}[Uniform reflection]\label{exact}
Over $\ZFC$ each of the following sentences is equivalent to $\RFN_{\Sigma^0_1}(\ZFC)$.
\begin{align}
 &\forall a\ \big(\Prf_{\IZF}(\tau(a))\to\Prf_{\Th}(a)\big),\label{ut}\\
 &\forall a\ \big(\Prf_{\IZF}(\nu(a))\to\Prf_{\Th}(a)\big).\label{un}
\end{align}
The conjunction of the arithmetized equivalences in Theorem~\ref{main} has this same strength.
\end{theorem}

The upper bound turns on the difference between $\Prf_{\Th}(a)$ and $\Prf_{\ZFC}(\npr_{\Th}(a))$. The latter says that $\ZFC$ proves the former with its input written as a numeral.

\begin{proposition}\label{uniform}
The following statement is provable in $\ZFC$.
\begin{equation}\label{outer}
 \forall a\ \Big(\big(\Prf_{\IZF}(\tau(a))\vee\Prf_{\IZF}(\nu(a))\big)
     \to\Prf_{\ZFC}\big(\npr_{\Th}(a)\big)\Big)\,.
\end{equation}
\end{proposition}
\begin{proof}
Work in $\ZFC$. Fix a proof code witnessing either disjunct and an arbitrary set model $M$ of $\ZFC$. We show
\begin{equation*}
           \operatorname{Sat}(M,\npr_{\Th}(a),\varnothing).
\end{equation*}
Here $\operatorname{Sat}$ is the satisfaction relation for set structures in the ambient theory. Classical completeness will then give~\eqref{outer}, including the case in which there is no such model.

\smallskip\noindent\emph{Codes and numerals.}
Write $\iota(k)$ for the value of $\bar k$ in $M$. Induction on $k$ shows that the elements of $\iota(k)$ in $M$ are exactly the $\iota(i)$ for $i<k$. Thus each ambient finite tuple from $M$ can be coded in $M$ by a sequence of the corresponding length. Induction on finite computations shows that the syntax constructors and proof checks commute with $\iota$. In particular, a scheme instance in the given proof is carried to the corresponding instance in the syntax of $M$. We use ambient formula codes as arguments of $\operatorname{Sat}$. The numbers $\iota(k)$ occur as data \emph{in} $M$.

\smallskip\noindent\emph{Definable expansions.}
Suppose that a predicate on $M$ is given by
\begin{equation*}
             Q(\bar x)\quad\Longleftrightarrow\quad
             \operatorname{Sat}(M,\phi,(\bar x,\bar p))
\end{equation*}
for an ambient formula code $\phi$ and parameters $\bar p$ from $M$. In the expansion by $Q$, Separation and Replacement still hold. In any instance replace $Q$ by its defining formula, renaming bound variables, and use the substitution lemma for satisfaction. The resulting instance holds in $M$ by hypothesis. This argument is uniform in $\phi$ and works for any finite list of predicates. It gives ordinal induction in the expansion as well. Given a counterexample $\alpha$, Separation on $\alpha+1$ in $M$ would give a nonempty set of counterexamples with a least member in $M$.

\smallskip\noindent\emph{Values of formulas.}
The small sites and the hierarchy up to any specified stage are coded by sets in $M$. For a material formula with ambient code $e$, recursively construct an ambient formula $\Phi_e$ defining the graph of its value. Use a fixed number of arguments for $\Phi_e$. One argument codes the site and the context, another is a finite sequence in $M$ listing each name with its stage bound, and the last is the proposed subobject. A variable list of length $k$ calls for a sequence of length $\iota(k)$. At atoms use equality or membership at a common bound. At a connective apply the corresponding operation on subobjects. At a quantifier form the set of projected values attained at some ordinal stage by the matrix, using its previously constructed graph in Separation on the set of subobjects. Take the join or meet of this set. The recursion produces formulas, so no truth predicate for the universe of $M$ is needed.

Induct on the formula tree in the ambient theory. For a subformula of code $e$ the induction assertion concerns $\operatorname{Sat}(M,\Phi_e,\bar p)$ for \emph{all} admissible parameter tuples $\bar p$, including those obtained by changing context or adjoining a generic name. At each step expand $M$ by the graphs of the immediate subformulas. The verification of the step is now a fixed argument in the expanded language. This proves existence and uniqueness of the values, compatibility with substitution and change of context, and the quantifier clauses of Lemma~\ref{material}. The same observation applies to its axiom checks. For Collection, Replacement in the expansion bounds the first occurrences of the attained subobjects $R_\beta$. For set induction, ordinal induction in the expansion proves the required assertion at every stage of $M$. Neither step assumes external well-foundedness of $M$.

For the fixed assignment, first append the syntactic proof reducing $A^\theta$ to the typed sentence $A[\delta]$ as in Section~\ref{finish}. Induction on the resulting derivation, or on the given table derivation, now gives the material interpretation of its conclusion. The finite-type identifications, Lemma~\ref{truthlemma} and the two pullbacks are verified by the same ambient inductions on their respective syntax. At each constructor the finite-type reading and the relation recovered from the tables agree with the corresponding readings of the internal syntax, since the constructor commutes with $\iota$. All site and cardinal calculations take place in $M$. Consequently~\eqref{baseeq} in $M$ supplies a proof in the sense of $M$ of the sentence with internal code $\iota(a)$.

All the inductions above use a single satisfaction relation for set structures, uniformly in the input codes. This proves the desired satisfaction assertion and hence~\eqref{outer}. A proof witness in $M$ may lie outside the range of $\iota$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{exact}]
Numeral evaluation and the partial truth clauses for the fixed proof-checking formula give, in $\ZFC$,
\begin{equation}\label{decodeproof}
     \forall a\ \big(\operatorname{True}_{\Sigma^0_1}(q(a))
                      \longleftrightarrow\Prf_{\Th}(a)\big).
\end{equation}
Indeed the value of $\bar a$ is $a$ by induction, and the witnesses on both sides are precisely the accepting proof certificates. Apply reflection to~\eqref{outer} at $s=q(a)$ and use~\eqref{decodeproof}. This proves both~\eqref{ut} and~\eqref{un}.

For the remaining implications the constructions in Section~\ref{easy} transform proofs uniformly. Extend each finite assignment by $\bot$ on letters used only in a proof, and rename proof variables away from the parameter list. Substitution, universal closure and the pullback along $x\mapsto x\cap X$ then act on finite syntax. Conversely the full characterization contains both uniform converses.
\end{proof}

A set model of $\ZFC$ with standard natural numbers would also suffice for the upper bound. In that case the witness in Proposition~\ref{uniform} is an actual proof code.

\subsection{A negative interpretation of arithmetic consequences}
For the reverse implications we cannot start by extracting a halting run from a classical proof. Instead we transport a doubly negated existence statement into $\IZF$. We give the details of a direct extensional variant of the negative interpretation of classical set theory~\cite{Friedman}. Write $jC$ for $\neg\neg C$.

\begin{lemma}\label{negative}
Uniformly in the code of an arithmetic $\Sigma^0_1$ sentence $\sigma$, $\ZFC$ proves the implication
\begin{equation*}
  \Prf_{\ZFC}(\ulcorner\sigma\urcorner)
       \ \longrightarrow\ \Prf_{\IZF}(\ulcorner j\sigma\urcorner)\,.
\end{equation*}
\end{lemma}
\begin{proof}
\emph{Removing Choice.}
Relativize a $\ZFC$ derivation to the constructible universe. G\"odel's inner model theorem~\cite[Theorems 13.16 and 13.18]{Jech} gives a $\ZF$ proof of the relativized conclusion. Arithmetic is absolute since the constructible universe has the same $\omega$ and the same arithmetic operations. This transformation is uniform on proofs. For clarity, the scheme checks use reflection in the constructible hierarchy for the finite list of subformulas of the instance after rewriting it in terms of $\neg,\wedge,\exists$. Starting above the parameters, bound the least levels of witnesses for existential subformulas with arguments in the current level, when such witnesses exist in the constructible universe. Replacement gives a common bound. Choose the next level strictly above the current one and this bound. Iterating through $\omega$ steps and taking the union gives a level correct for this list, by formula induction. Definability over that level gives Separation at the next level. For Replacement first bound the levels of the unique outputs by ambient Replacement, then use Separation. The list and the resulting derivations are obtained recursively from the instance.

\emph{Extensional equality.}
Work now in $\IZF$. Call a set relation $R$ a bisimulation if for each $aRb$,
\begin{equation*}
  (\forall x\in a\,j\exists y\in b\,xRy)
      \ \wedge\ (\forall y\in b\,j\exists x\in a\,xRy)\,.
\end{equation*}
Write $a\sim b$ if some such $R$ relates $a$ to $b$, and put $x\in^*b$ if $j\exists y\in b\,(x\sim y)$. The diagonal on a transitive set containing $a$ proves reflexivity. Such a set is obtained by iterating unions through $\omega$. Inverses give symmetry, and relational composition gives transitivity. For the latter, match a member first in the middle set and then in the final set. Both double negations can be eliminated into the stable goal $j\exists z$ with the composite match. The reverse matching condition follows in the same way.

We have
\begin{equation}\label{bisim}
 a\sim b\ \longleftrightarrow\ (\forall x\in a\,x\in^* b)\wedge(\forall y\in b\,y\in^* a)\,.
\end{equation}
Every related pair in a witnessing relation is itself $\sim$-related, which proves the forward implication. Conversely take a transitive set $T$ containing $a,b$. By full Separation restrict $\sim$ to $T^2$ and adjoin $(a,b)$. The forward implication gives the matching conditions for all the old pairs, since all their members lie in $T$. The hypothesis gives the forward matches for the new pair. For the reverse matches use symmetry to write $y\sim x$ as $x\sim y$. The resulting relation witnesses $a\sim b$.

It follows that $\sim$ is stable, and $\in^*$ respects $\sim$ in both arguments by transitivity and~\eqref{bisim}. Translate equality by $\sim$ and membership by $\in^*$. Keep $\bot,\wedge,\to,\forall$, and prefix the translations of disjunctions and existentials by $j$. Every translated formula $C^*$ is stable and invariant under $\sim$. Thus disjunction and existential elimination into translated conclusions are valid, and double-negation elimination holds for every translated formula. This verifies classical inference. For bounded quantifiers the useful clauses are
\begin{align*}
 (\forall x\in a\,C)^*&\ \longleftrightarrow\ \forall x\in a\,C^*,\\
 (\exists x\in a\,C)^*&\ \longleftrightarrow\ j\exists x\in a\,C^*\,.
\end{align*}
Indeed ordinary membership implies $\in^*$, and a witness to interpreted membership may be replaced under $j$ by an actual member, using invariance and stability of the goal.

\emph{Set axioms.}
Extensionality follows from~\eqref{bisim}. The empty set, pairs and unions represent their translations. For example $x\in^*\bigcup a$ is equivalent to $j\exists u\in a\,(x\in^*u)$ by combining the two existential witnesses under $j$. Separation uses $\{x\in a:C^*(x)\}$. For Power Set use $\pow(a)$. If $b$ is an interpreted subset of $a$, put $c=\{u\in a:u\in^* b\}$. Each $x\in b$ belongs to $a$ in the interpreted sense, so under $j$ it has a match in $a$, necessarily in $c$. Every member of $c$ belongs to $b$ in the interpreted sense. Thus $b\sim c$ by~\eqref{bisim}, proving the required membership in $\pow(a)$. The converse follows from invariance and stability of interpreted inclusion.

For Collection the translated premise is $\forall x\in a\,j\exists y\,C^*(x,y)$. Apply ordinary Collection to the set
\begin{equation*}
                   a'=\{x\in a:\exists y\,C^*(x,y)\}\,.
\end{equation*}
If $b$ collects witnesses there, then for each $x\in a$ we have $j(x\in a')$, hence $j\exists y\in b\,C^*(x,y)$. This gives the translated conclusion without moving a double negation across a universal quantifier. Set induction follows directly from the bounded universal clause and ordinary set induction. These verifications use the presentation of $\ZF$ by Collection, Separation and set induction, classically equivalent to the usual one.

\emph{Natural numbers.}
Ordinary successor $x\cup\{x\}$ represents interpreted successor, by the pair and union calculations. Thus $\omega$ is interpreted as inductive. By induction in $\IZF$, every interpreted inductive set contains every $n\in\omega$ in the $\in^*$ sense, so $\omega$ is also least. Interpreted set induction gives $\neg(x\in^*x)$, since $x\in^* x$ would apply the induction hypothesis for its members to $x$ itself. For $m,n\in\omega$, a strict inequality in either direction together with $m\sim n$ would contradict that fact. Trichotomy on $\omega$ therefore yields $m\sim n$ exactly when $m=n$, and decidability gives $m\in^*n$ exactly when $m<n$.

Write the recursion equations for the graph of addition as universal implications, using successor graphs in the step. Their translations give the translated graph at $(m,n,m+n)$ by induction on $n$, since the actual successors satisfy the translated successor graphs. For an output $q\in\omega$ translated uniqueness gives $q\sim m+n$, hence $q=m+n$. Multiplication follows by the same induction using addition. More generally, let $G_t(\bar n,q)$ be the graph obtained by expanding an arithmetic term $t$. Induction on terms gives $G_t^*(\bar n,t(\bar n))$, and interpreted uniqueness gives $q\sim t(\bar n)$ for every interpreted output $q$. Hence
\begin{equation*}
 j\exists q\,\big(G_t^*(\bar n,q)\wedge C^*(q)\big)
 \ \longleftrightarrow\ C^*(t(\bar n))
\end{equation*}
by invariance and stability. The bounded quantifier clauses now reduce each arithmetic bound to an ordinary finite range. Induction on the matrix, using decidability at each step, shows that bounded arithmetic formulas on natural numbers are unchanged. The translated existential block over $\omega$ is equivalent to $j\sigma$, since nested double negations under an outer doubly negated existential collapse. This proves the claimed transformation.

All formulas defining $\sim$ and $\in^*$ are fixed. The logical steps use fixed proof patterns, and each scheme check inserts the translated matrix in an instance of the indicated scheme. Induction on formula and proof codes in $\ZFC$ therefore verifies the transformation for all input codes.
\end{proof}

\subsection{Recovering reflection from either test}
We need a single family of sentences with two properties. A true arithmetic input must give an actual finite proof in $\Th$, whereas a proof of the input in $\ZFC$ need only give proofs of the two tests in $\IZF$. The difference is precisely the information supplied by either converse.

\begin{lemma}[Encoding arithmetic witnesses]\label{bridge}
There is a primitive recursive map $b$ from arithmetic $\Sigma^0_1$ sentence codes to source sentence codes such that $\ZFC$ proves, for all such $s$,
\begin{align}
 \operatorname{True}_{\Sigma^0_1}(s)
   &\ \longleftrightarrow\ \Prf_{\Th}(b(s)),\label{bridge-truth}\\
 \Prf_{\ZFC}(\operatorname{set}(s))
   &\ \longrightarrow\
      \Prf_{\IZF}(\tau(b(s)))\wedge\Prf_{\IZF}(\nu(b(s))).\label{bridge-test}
\end{align}
\end{lemma}
\begin{proof}
For $s=\ulcorner\sigma\urcorner$ with $\sigma=\exists\bar u\,\chi(\bar u)$ and $\chi$ bounded, form a counter program $P_\sigma$ searching the boxes $[0,N]^k$ in order, where $k$ is the length of $\bar u$. It halts on finding a tuple satisfying $\chi$. In dimension zero each box contains just the empty tuple.

Implement addition and multiplication by increments and repeated addition, and comparisons by parallel decrements of copies. Use temporary registers so that the test preserves its inputs. Boolean operations combine decisions and a bounded quantifier adds a loop over its range. Recursion on terms and formulas produces the code and an $\IZF$ proof that each test terminates with the correct answer and restores the temporary registers. The loop proofs use induction on the number of iterations, concatenating finite sequences of configurations.

The outer induction proves that for every $N$ there is a finite run from the initial state that has either halted or reached the entry to box $N+1$ with all tests in $[0,N]^k$ unsuccessful. A witness to $\sigma$ rules out the second alternative for $N$ the maximum of zero and its coordinates. We have thus produced an $\IZF$ proof that $\sigma$ implies the existence of a finite halting run. In the ambient $\ZFC$ the same inductions, using partial arithmetic truth, show that $P_\sigma$ halts exactly when $\operatorname{True}_{\Sigma^0_1}(s)$ holds.

Write $P=P_\sigma$ and set $B_P=\nn A_P$, with $A_P$ as in~\eqref{machine}. Put $b(s)=\ulcorner B_P\urcorner$. A halting run gives an intuitionistic proof of $A_P$ by~\eqref{machine} and hence a $\Th$-proof of $B_P$. If $P$ never halts, the classical structure of Section~\ref{effective} refutes $B_P$ as well as $A_P$. It satisfies every instance of~\eqref{scheme} by taking $y=x$ when $F$ holds and $y=0$ otherwise. First-order soundness gives~\eqref{bridge-truth}.

For~\eqref{bridge-test} we claim that from $\sigma$ one can derive in $\IZF$ both $A_P^\theta$ and the assertion $A_P$ on $\pow(\omega)$ for arbitrary fixed tables. In either interpretation assume the configuration premises. Given a halting run $c_0,\ldots,c_n$ with $n$ transitions, build a successor chain $b_0,\ldots,b_n$ starting at a $Z$-witness. Induction on its length extends a finite sequence by one existential witness at a time, even when the successor relation is given by an unbounded set formula. All register values at time $s$ are at most $s$. By induction on $s\le n$, the configuration at time $s$ satisfies its label predicate with value $h$ represented by $b_h$. Formally the induction formula is a finite disjunction over the program labels. Each instruction supplies its own induction step by the corresponding rule of $A_P$. At the halt label this gives the required conclusion.

Consequently $\IZF$ proves
\begin{equation*}
     j\sigma\to B_P^\theta,\qquad j\sigma\to H_{B_P}^\omega\,.
\end{equation*}
For the second implication first fix the tables, derive $\nn A_P$ for those tables, and only then universally generalize. These two proofs are obtained uniformly from the code of $\sigma$ by the indicated recursions.

Given a $\ZFC$ proof of the set translation of $\sigma$, Lemma~\ref{negative} supplies an $\IZF$ proof of $j\sigma$. Composing it with the two derivations just constructed proves~\eqref{bridge-test}.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{exact}]
Work in $\ZFC$ and fix an arbitrary arithmetic $\Sigma^0_1$ sentence code $s$. If $\Prf_{\ZFC}(\operatorname{set}(s))$ holds, take the first conjunct of~\eqref{bridge-test} under hypothesis~\eqref{ut}, or the second under hypothesis~\eqref{un}. Either hypothesis alone gives $\Prf_{\Th}(b(s))$. Now~\eqref{bridge-truth} gives $\operatorname{True}_{\Sigma^0_1}(s)$. Generalizing over $s$ proves $\RFN_{\Sigma^0_1}(\ZFC)$. The full characterization implies either hypothesis, completing the proof.
\end{proof}

\begin{corollary}[One binary predicate]\label{binaryreflection}
Fix a binary letter $E$. Over $\ZFC$ each of~\eqref{ut} and~\eqref{un} is still equivalent to $\RFN_{\Sigma^0_1}(\ZFC)$ when $a$ ranges only over sentences in the language of $E$. Here $\Prf_{\Th}$ still allows auxiliary letters in proofs.
\end{corollary}
\begin{proof}
The upper bounds follow by restriction. For the lower bounds use $P=P_\sigma$ as in Lemma~\ref{bridge}, choosing its letters effectively to avoid $E$. Apply the binary encoding of Section~\ref{effective} \emph{before} double negation, setting
\begin{equation*}
             C_P=(A_P)^E,\qquad D_P=\nn C_P\,.
\end{equation*}
We verify the two clauses of the lemma with $b(s)=\ulcorner D_P\urcorner$.

If $P$ halts, the intuitionistic derivation of $A_P$ relativizes to one of $C_P$. If $P$ never halts, the graph constructed from the classical countermodel in Section~\ref{effective} refutes both $C_P$ and $D_P$. Its vertices include a copy of $\mathbb N$. Well-order them, use the least as $0$, a different vertex as $e$, and maximum as join. Give the other predicate letters empty interpretations. The resulting structure satisfies $\Th$, proving the truth clause.

For the proof clause, work in $\IZF$ under $\sigma$. Interpret $E$ by $\theta_E$ on all sets or by a fixed table on $\pow(\omega)$. Fix arbitrary tags and assume the domain $E(d,x)$ is inhabited. Under the translated configuration premises the zero witness lies in this domain, and each member has a successor in it for the translated successor predicate. The finite-chain induction goes through with the extra requirement that every entry satisfy $E(d,x)$. Only the defining formula of the domain is used, so the argument also works on a proper class. The row and coordinate quantifiers in the encoding retain their full ambient range. The configuration induction gives a halt tuple in the guarded domain.

Discharge the premises and generalize over the tags to obtain $C_P$ in the chosen interpretation. By monotonicity of double negation, $j\sigma$ now implies $D_P$ in that interpretation. In the table case generalize over the table at this last step. These uniform derivations give the proof clause by Lemma~\ref{negative}. Applying either restricted converse to $D_P$ now gives the truth of the original arithmetic sentence, as in Theorem~\ref{exact}.
\end{proof}

Double negation plays two different roles in the proof. In~\eqref{scheme} it makes a restriction depend on a stable proposition. In $B_P$ it allows the negative interpretation to carry a classical proof through the two tests without extracting a halting time in $\IZF$. The classical countermodel detects nonhalting even after this second use of double negation.

\end{document}